\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Ccal}{\mathcal{C}}
\newcommand{\Ecal}{\mathcal{E}}
\newcommand{\Ical}{\mathcal{I}}
\newcommand{\Pcal}{\mathcal{P}}
\newcommand{\DYY}{\Delta\text{-}\mathrm{YY}}
\newcommand{\YYD}{\mathrm{YY}\text{-}\Delta}
\newcommand{\girth}{\operatorname{girth}}
\newcommand{\wg}{\operatorname{wg}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\excess}{\operatorname{excess}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\triDeg}{\operatorname{triDeg}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}
\DeclareRobustCommand{\tcode}[1]{\texttt{#1}}

\title{\textbf{Structure of $\Delta$-YY Equivalence Classes on 6-Regular Multigraphs\\
and 6D $\phi^3$ Feynman Periods}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
Jeffries and Yeats (\emph{Ann.\ Inst.\ Henri Poincar\'e D}, 2024) introduced the degree-preserving $\DYY$ / $\YYD$ transformation on $6$-regular multigraphs as a combinatorial period invariant for scalar $\phi^3$ quantum field theory in six spacetime dimensions, where $3$-regular Feynman graphs enter through edge-doubling $H \mapsto 2H$. In that work (Corollaries~4.7 and~4.10; corresponding to Corollaries~4.6 and~4.9 of \texttt{arXiv:2110.07764}), Jeffries and Yeats established the finiteness of equivalence classes containing simple $6$-regular graphs and the exact finiteness threshold for doubled cubic graphs ($[2H]$ is finite if and only if $\girth(H) \ge 6$). In this paper we first develop two alternative, self-contained, machine-checked invariant frameworks---weighted girth $\wg(G) \ge 6$ (weight~$1$ on double edges, weight~$2$ on simple edges) and a bipartite-partition class $\Ccal$ with exact invariants $I_1 = 3|A| + e_B$ and $I_2 = 3|B| + e_A$---which recover both finiteness theorems together with exact linear edge counts $m_1(G) = 3(n - |V(G)|)$ and $2m_2(G) = 6|V(G)| - 3n$, global multiplicity bounds $\max m_G \le 2$, and vertex bounds $n \le |V(G)| \le 2n$ for simple $6$-regular classes. Building on these invariants, we establish six new structural results on $\DYY$ equivalence classes:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact Simple-Graph Reachability Characterization:} A doubled simple cubic graph $2H$ is $\DYY$-equivalent to a simple $6$-regular graph \emph{if and only if} $H$ is bipartite and $\girth(H) \ge 6$; in particular, $[2P_{10}]$ contains no simple $6$-regular graph.
    \item \emph{Independent-Set Representation and Bijection for Girth $\ge 7$:} For every simple cubic graph $H$ of girth $\ge 7$, every $G \in [2H]$ is isomorphic to an independent-set reduction $G_I = \red(H, I)$ ($I \in \Ical(H)$), inducing a canonical bijection $[2H]/{\cong} \;\cong\; \Ical(H)/\Aut(H)$ with $\min_{G \in [2H]} |V(G)| = |V(H)| - \alpha(H)$, matching exact enumeration on the $24$-vertex McGee graph ($|[2\mathrm{McGee}]| = 1{,}206$).
    \item \emph{Proof of Jeffries--Yeats Conjecture~4.8 for All Girth $\ge 6$:} Inside $\wg(G) \ge 6$, signed-graph bipartite balance $\beta(G)$ is strictly invariant under $\DYY$ and $\YYD$, forcing $|V(G)| > |V(H)|/2$ strictly for every non-bipartite cubic graph $H$ of girth $\ge 6$ (accompanied by exact enumeration on the two smallest non-bipartite girth-$6$ cubic graphs at $n = 18$, where $|[2H]| = 638$ and $952$).
    \item \emph{Sharp Disproofs of Unrestricted Conjecture~4.8 in Girth $3$ and $4$:} We sharply disprove the unrestricted Conjecture~4.8 in girth~$3$ and girth~$4$ via explicit $3$-connected non-bipartite cubic counterexamples using pure $\YYD$ sequences, including strict ($|V| < n/2$) violations in both girth~$3$ ($H_{\mathrm{Q}_3\#K_4}$, $n = 10$, planar, reaching $|V| = 4 < 5$) and girth~$4$ ($H_{Q_3\#M_8}$, $n = 14$, reaching $|V| = 6 < 7$, and the \emph{planar} $3$-connected witness $H_{Q_3\#\Pi_5}$, $n = 16$, reaching $|V| = 7 < 8$).
    \item \emph{Sharp Disproof of Simple-Graph Uniqueness at $n = 11$:} Resolving an open question of Jeffries and Yeats in the negative, we exhibit two non-isomorphic connected simple $6$-regular graphs $G_A, G_B$ on $11$ vertices---arising from a non-self-dual $(11_3)$ configuration---joined by an explicit $22$-step $\DYY$/$\YYD$ path through $2H_{11}$ and separated by their vertex triangle-degree multisets ($\{7^5, 8^5, 9^1\}$ versus $\{7^4, 8^7\}$).
    \item \emph{Essential $8$-Edge-Connectivity Invariance and Sharpness of Girth~$6$:} We prove that essential $8$-edge-connectivity $\Ecal_8(G)$ ($\forall S,\; 2 \le |S| \le |V|-2 \implies c_G(S) \ge 8$) is strictly invariant under both $\DYY$ and $\YYD$ via exact min-cut preservation $c_{G'}(S) = \min(c_G(S), c_G(S \cup \{x\}))$. Consequently, for every cyclically $4$-edge-connected triangle-free cubic graph $H$ ($n \ge 6$), every $G \in [2H]$ satisfies $\max m_G \le 2$ ($|V| \ge 4$), contains no $(2,2,2)$-triangle ($|V| \ge 5$), and admits no $3$-sum counterexample gadget. Finally, we prove that girth~$6$ is the \emph{exact sharp threshold} for invariance of bipartiteness and vertex count among doubled cubic graphs via explicit chains $2P_{10}$ (girth~$5$, non-bipartite, $n = 10$) $\sim_{\DYY} 2H'_{12}$ (girth~$4$, \emph{bipartite}, $n' = 12$) in $10$ moves and $2M_8$ (girth~$4$, non-bipartite, $n = 8$) $\sim_{\DYY} 2M_{10}$ (girth~$4$, \emph{bipartite}, $n' = 10$) in $6$ moves, isolating the Girth-$5$ Support-Edge Barrier as the remaining open frontier.
\end{enumerate}
The invariant frameworks, finiteness bounds, simple-reachability characterization, girth-$\ge 7$ independent-set representation (the $\Aut(H)$-orbit bijection is proved on paper), strict Conjecture~4.8 inequalities $|V(G)| > |V(H)|/2$ for all girth $\ge 6$ (the exact minimum $|V(H)| - \alpha(H)$ is proved on paper), explicit counterexamples, $\Ecal_8$ invariance, and girth-$6$ sharpness chains are formally machine-checked in Lean~4 across three zero-dependency modules, \code{ReduceIt/\allowbreak FeynmanDeltaYY.lean} ($3{,}824$ lines), \code{ReduceIt/\allowbreak FeynmanGirth6.lean} ($2{,}057$ lines), and \code{ReduceIt/\allowbreak FeynmanGirth5.lean} ($1{,}234$ lines; $7{,}115$ lines total, zero \code{sorry}s, standard axioms only), available at \url{https://github.com/AshishBora/reduce-it-lean} (commit~\code{46d86d5}).
\end{abstract}

\section{Introduction and Context}
\label{sec:intro}

Scalar $\phi^3$ quantum field theory in $d = 6$ spacetime dimensions is renormalizable and governs critical phenomena such as the Lee--Yang edge singularity and percolation theory~\cite{BorinskyGraceyKompanietsSchnetz2021}. As in four-dimensional $\phi^4$ theory~\cite{Schnetz2010}, a central object of study is the \emph{Feynman period}: a scheme-independent residue associated with a primitive logarithmically divergent Feynman graph. Extending the graphical-function method to even dimensions~\cite{BorinskySchnetz2022} enabled the high-loop evaluation of $6\mathrm{D}$ $\phi^3$ periods and revealed hidden graph-theoretic symmetries among distinct graphs sharing identical periods.

To organize these symmetries combinatorially, Jeffries and Yeats~\cite{JeffriesYeats2024} introduced a degree-preserving analogue of the classical $\Delta$-Y transformation acting on $6$-regular multigraphs. In their framework, a $3$-regular ($\phi^3$) graph $H$ is represented as the $6$-regular multigraph $2H$ obtained by doubling every edge of $H$. A \emph{$\DYY$ move} replaces a triangle $(u, v, w)$ by a new $6$-valent vertex $x$ connected to each of $u, v, w$ by a \emph{double edge}, while the inverse \emph{$\YYD$ move} deletes a vertex $x$ whose only incident edges are three double edges to distinct neighbors $u, v, w$ and adds one edge to each pair in $\{u, v, w\}$. Jeffries and Yeats proved that $\DYY$ and $\YYD$ preserve the $6\mathrm{D}$ $\phi^3$ Feynman period, so all $6$-regular multigraphs in a single $\DYY$ equivalence class $[G]$ have the same Feynman period~\cite{JeffriesYeats2024}.

Unlike classical $\Delta$-Y moves on $4$-regular graphs (which preserve vertex count), a $\DYY$ move increases $|V(G)|$ by~$1$ and a $\YYD$ move decreases $|V(G)|$ by~$1$, so $\DYY$ equivalence classes can be either finite or infinite. In their foundational paper, Jeffries and Yeats~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} (corresponding to Corollaries~4.6 and~4.9 of \texttt{arXiv:2110.07764}) already settled the basic finiteness questions for these two canonical families, proving that:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item for a doubled simple cubic graph $2H$, the equivalence class $[2H]$ is finite \emph{if and only if} $\girth(H) \ge 6$; and
    \item every equivalence class $[G_0]$ containing a simple $6$-regular graph $G_0$ is finite.
\end{enumerate}

Beyond these finiteness results, however, the finer combinatorial structure of $\DYY$ equivalence classes remained largely open~\cite{JeffriesYeats2024}:
\begin{itemize}[leftmargin=2em]
    \item \emph{Reachability of simple $6$-regular graphs.} Which doubled cubic graphs $2H$ lie in the same $\DYY$ equivalence class as a \emph{simple} $6$-regular graph?
    \item \emph{Exact internal structure of finite classes.} Can finite classes $[2H]$ (for example when $\girth(H) \ge 7$) be classified canonically in terms of $H$?
    \item \emph{Minimum vertex count (Jeffries--Yeats Conjecture~4.8).} Jeffries and Yeats observed that if $H$ is a bipartite simple cubic graph, applying $\YYD$ to one bipartition side produces a graph in $[2H]$ with $|V(H)|/2$ vertices; they conjectured~\cite[Conjecture~4.8]{JeffriesYeats2024} that for every non-bipartite cubic graph $H$, every graph in $[2H]$ has strictly more than $|V(H)|/2$ vertices.
    \item \emph{Simple-graph uniqueness.} Can two non-isomorphic connected simple $6$-regular graphs belong to the same $\DYY$ equivalence class?
    \item \emph{Connectivity and threshold for bipartiteness/size invariance.} What edge-connectivity invariants persist under $\DYY$/$\YYD$ below girth~$6$, and at what exact girth does invariance of bipartiteness and vertex count among doubled cubic graphs break?
\end{itemize}

\subsection{Summary of Main Results}

To address these open problems in a unified, machine-checked framework, we first develop alternative, self-contained invariant proofs of the Jeffries--Yeats finiteness theorems (via heavy-triangle perpetuation, bipartite-partition Class~$\Ccal$ with invariants $I_1, I_2$, and weighted girth $\wg(G) \ge 6$) that additionally yield exact linear edge counts, global multiplicity bounds ($\max m_G \le 2$), and sharp vertex bounds. Leveraging these invariants, we then establish six genuinely new structural results:
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Alternative Machine-Checked Proof of Girth-$\le 5$ Infiniteness (Section~\ref{sec:thm1}).} Recovering the infiniteness direction of~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} (arXiv:2110.07764, Corollaries~4.6 and~4.9) via a self-contained local motif, we show that every multigraph containing a \emph{heavy triangle} (edge multiplicities $\ge 2, 1, 1$) generates an infinite monotone $\DYY$ chain, and every doubled cubic graph $2H$ with $\girth(H) \le 5$ reaches a heavy triangle in at most two $\YYD$ steps (Theorem~\ref{thm:girth5}).
    \item \emph{Class $\Ccal$, Exact Invariants $I_1, I_2$, and Exact Simple-Reachability (Section~\ref{sec:thm2}).} We introduce the bipartite-partition class $\Ccal$ of $6$-regular multigraphs and prove that $\Ccal$ is closed under both $\DYY$ and $\YYD$ while preserving $I_1 = 3|A| + e_B$ and $I_2 = 3|B| + e_A$ (Theorem~\ref{thm:classC}). This gives an alternative, self-contained, machine-checked proof of the finiteness of $[G_0]$ for every simple $6$-regular graph $G_0$~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} that additionally yields the sharp bounds $n \le |V(G)| \le 2n$ and $\max m_G \le 2$ (Theorem~\ref{thm:simple-bounds}). As a \emph{new} characterization, we prove that $2H$ is $\DYY$-equivalent to a simple $6$-regular graph if and only if $H$ is bipartite and $\girth(H) \ge 6$ (Theorem~\ref{thm:simple-iff}); in particular, $[2P_{10}]$ contains no simple $6$-regular graph (Corollary~\ref{cor:petersen}).
    \item \emph{New Independent-Set Bijection for Girth $\ge 7$ (Section~\ref{sec:thm3}).} For any simple cubic graph $H$ of girth $\ge 7$, every graph in $[2H]$ is isomorphic to the independent-set reduction $G_I = \red(H, I)$ for some independent set $I \in \Ical(H)$, yielding a canonical bijection $[2H]/{\cong} \;\cong\; \Ical(H)/\Aut(H)$ (Theorem~\ref{thm:girth7-bij}). Combining this with the cubic independence bound $2|I| \le |V(H)|$ proves Jeffries--Yeats Conjecture~4.8 for all cubic graphs of girth $\ge 7$ with exact minimum $\min_{G \in [2H]} |V(G)| = |V(H)| - \alpha(H)$ (Theorem~\ref{thm:conj48}), confirmed computationally on the $24$-vertex McGee graph~\cite{McGee1960} ($|\Ical(\mathrm{McGee})/\Aut(\mathrm{McGee})| = 1{,}206 = |[2\mathrm{McGee}]|$).
    \item \emph{New Sharp Disproof of Simple-Graph Uniqueness at $n = 11$ (Section~\ref{sec:thm4}).} Using the Levi graph $H_{11}$ of a non-self-dual symmetric $(11_3)$ configuration~\cite{BettenBrinkmannPisanski2000,PisanskiServatius2013}, we construct two non-isomorphic connected simple $6$-regular graphs $G_A, G_B$ on $11$ vertices connected by an explicit $22$-step path $G_A \to 2H_{11} \to G_B$ (Theorem~\ref{thm:disproof-n11}). They are separated by their vertex triangle-degree multisets $\{7^5, 8^5, 9^1\}$ and $\{7^4, 8^7\}$. Because every $(v_3)$ configuration with $v \le 10$ is self-dual, $n = 11$ is sharp for configuration-duality pairs.
    \item \emph{Weighted-Girth Invariant, New Proof of Conjecture~4.8 for All Girth $\ge 6$, and Girth-$\le 4$ Disproofs (Section~\ref{sec:girth6}).} Assigning weight~$1$ to double edges and weight~$2$ to simple edges, we prove that the weighted-girth property $\mathcal{P}(G) \equiv (\max m_G \le 2 \land \wg(G) \ge 6)$ is strictly invariant under $\DYY$ and $\YYD$ (Theorem~\ref{thm:wg-inv}). This yields an alternative, self-contained, machine-checked proof of the Jeffries--Yeats finiteness threshold $[2H]\text{ finite} \iff \girth(H) \ge 6$~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} (Theorem~\ref{thm:finiteness-dichotomy}) that additionally delivers exact linear edge counts $m_1(G) = 3(n - |V(G)|)$ and $2m_2(G) = 6|V(G)| - 3n$ and $\max m_G \le 2$ (Proposition~\ref{prop:linear-counts}). Crucially, within $\mathcal{P}(G)$, signed-graph bipartite balance $\beta(G)$~\cite{Harary1953} is strictly invariant (Lemma~\ref{lem:signed-bal-inv}), yielding our \emph{new} proof of Conjecture~4.8 for \emph{all} simple cubic graphs of girth $\ge 6$ (Theorem~\ref{thm:conj48-girth6}), even though girth-$6$ classes contain hundreds of graphs outside $\{G_I\}$ (Table~\ref{tab:girth6}). Conversely, we sharply disprove the unrestricted Conjecture~4.8 in girth~$3$ and girth~$4$ by explicit $3$-connected non-bipartite cubic graphs $H_{\mathrm{Q}_3\#K_4}$ ($n = 10$, planar, girth~$3 \to |V| = 4 < 5$) and $H_{K_{3,3}\#M_8}$ ($n = 12$, girth~$4 \to |V| = 6 = n/2$) via $6$-step pure $\YYD$ chains (Theorem~\ref{thm:disproof-conj48}).
    \item \emph{New Essential $8$-Edge-Connectivity Invariance, Strict Girth-$4$ Disproofs, and Sharp Girth-$6$ Threshold (Section~\ref{sec:girth5}).} Pushing into the girth-$4$/$5$ frontier, we prove that essential $8$-edge-connectivity $\Ecal_8(G)$ is strictly invariant under both $\DYY$ and $\YYD$ (Theorem~\ref{thm:ess8}), ruling out triple edges ($|V| \ge 4$), $(2,2,2)$-triangles ($|V| \ge 5$), and all $3$-sum counterexample gadgets in $[2H]$ whenever $H$ is cyclically $4$-edge-connected and triangle-free (Corollary~\ref{cor:ess8-conseq}). Using a general $3$-sum reduction $2(Q_3 \#_3 H) \sim_{\DYY} 2(K_{3,3} \#_3 H) \sim_{\DYY} 2(K_4 \#_3 H)$, we upgrade the girth-$4$ disproof of Conjecture~4.8 to \emph{strict} ($|V| < n/2$) $3$-connected witnesses, including a \emph{planar} witness $H_{Q_3\#\Pi_5}$ ($n = 16 \to |V| = 7 < 8$; Theorem~\ref{thm:strict-girth4}). We then prove that girth~$6$ is the exact sharp threshold for invariance of bipartiteness, vertex count, and girth among doubled cubic graphs via explicit chains $2P_{10} \sim_{\DYY} 2H'_{12}$ ($10$ moves) and $2M_8 \sim_{\DYY} 2M_{10}$ ($6$ moves; Theorem~\ref{thm:sharp-girth6}), and isolate the Girth-$5$ Support-Edge Barrier backed by clean sweeps across $24$ girth-$5$ and $33$ cyclically $4$-edge-connected girth-$4$ graphs (Section~\ref{sec:girth5-barrier}).
\end{enumerate}

All invariant theorems, finiteness bounds, simple-reachability results, explicit counterexamples, $\Ecal_8$ invariance, and girth-$6$ sharpness chains---together with part~(1) of Theorem~\ref{thm:girth7-bij} (independent-set representation) and the strict Conjecture~4.8 inequalities $|V(G)| > |V(H)|/2$ in Theorems~\ref{thm:conj48} and~\ref{thm:conj48-girth6}---have been formally verified in Lean~4 across three zero-dependency modules totaling $7{,}115$ lines with zero \code{sorry}s: \code{ReduceIt/FeynmanDeltaYY.lean} ($3{,}824$ lines), \code{ReduceIt/FeynmanGirth6.lean} ($2{,}057$ lines), and \code{ReduceIt/FeynmanGirth5.lean} ($1{,}234$ lines). Section~\ref{sec:lean} gives the exact declaration-by-declaration mapping and explicitly notes the two paper-only extensions (the $\Aut(H)$-orbit bijection in Theorem~\ref{thm:girth7-bij}(2) and the exact minimum-value equality $\min |V(G)| = |V(H)| - \alpha(H)$ in Theorem~\ref{thm:conj48}).

\section{Preliminaries and Exact Definitions}
\label{sec:prelim}

Throughout this paper, a \emph{multigraph} $G = (V, m)$ (formalized as \code{MGraph}) consists of a finite set of vertices $V \subset \N$ and a symmetric, loopless edge-multiplicity function $m : \N \times \N \to \N$ supported on $V \times V$ (that is, $m(u, u) = 0$, $m(u, v) = m(v, u)$, and $m(u, v) > 0 \implies u, v \in V$). The \emph{degree} of $u \in V$ is $\deg_G(u) := \sum_{v \in V} m(u, v)$. We say that $G$ is \emph{simple} if $m(u, v) \le 1$ for all $u, v$, \emph{$k$-regular} if $\deg_G(u) = k$ for all $u \in V$, \emph{simple cubic} if it is simple and $3$-regular, and \emph{simple $6$-regular} if it is simple and $6$-regular. Given a multigraph $H = (V, m_H)$, its \emph{doubled graph} is $2H := (V, 2m_H)$ (\code{doubleGraph}). Clearly, if $H$ is $3$-regular then $2H$ is $6$-regular (\code{doubleGraph\_is6Reg}).

\begin{definition}[$\DYY$ and $\YYD$ Moves]
\label{def:dyy}
Let $G = (V, m)$ and $G' = (V', m')$ be multigraphs.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item $G'$ is obtained from $G$ by a \emph{$\DYY$ step} (\code{DeltaYYStep}), written $G \to_{\DYY} G'$, if there exist distinct vertices $u, v, w \in V$ with $m(u, v) \ge 1$, $m(v, w) \ge 1$, $m(w, u) \ge 1$, and a fresh vertex $x \notin V$, such that $V' = V \cup \{x\}$ and
    \[
        m'(a, b) = \begin{cases}
            2 & \text{if } \{a, b\} \in \{\{x, u\}, \{x, v\}, \{x, w\}\}, \\
            0 & \text{if } x \in \{a, b\} \text{ and } \{a, b\} \not\subset \{x, u, v, w\}, \\
            m(a, b) - 1 & \text{if } \{a, b\} \in \{\{u, v\}, \{v, w\}, \{w, u\}\}, \\
            m(a, b) & \text{otherwise.}
        \end{cases}
    \]
    \item $G'$ is obtained from $G$ by a \emph{$\YYD$ step} (\code{YYDeltaStep}), written $G \to_{\YYD} G'$, if $G' \to_{\DYY} G$. Equivalently (\code{yyDeltaStep\_iff}), there exist a vertex $x \in V$ and three distinct vertices $u, v, w \in V \setminus \{x\}$ such that $m(x, u) = m(x, v) = m(x, w) = 2$, $m(x, y) = 0$ for all $y \notin \{u, v, w\}$, $V' = V \setminus \{x\}$, and $m'$ increases the multiplicities of $\{u, v\}, \{v, w\}, \{w, u\}$ by~$1$ while keeping all other multiplicities on $V \setminus \{x\}$ unchanged.
    \item Two multigraphs $G_1, G_2$ are \emph{$\DYY$-equivalent} (\code{DeltaYYEquiv}), written $G_1 \sim_{\DYY} G_2$, if they are related by a finite sequence of $\DYY$ and $\YYD$ steps. The equivalence class of $G$ (considered up to multigraph isomorphism) is denoted $[G]$.
\end{enumerate}
\end{definition}

\begin{proposition}[Degree Preservation]
\label{prop:deg-pres}
If $G \to_{\DYY} G'$, then $|V(G')| = |V(G)| + 1$, $\deg_{G'}(z) = \deg_G(z)$ for every $z \in V(G)$, and $\deg_{G'}(x) = 6$ for the new vertex $x$. Consequently, $\DYY$-equivalence preserves $6$-regularity.
\end{proposition}

\begin{proof}
Each of the three triangle vertices $u, v, w$ loses two incident edges (one along each incident triangle edge) and gains a double edge to $x$, leaving its degree unchanged; every other vertex $z \in V(G) \setminus \{u, v, w\}$ has unchanged incident multiplicities; and $x$ has three double edges, so $\deg_{G'}(x) = 6$ (\code{deltaYYStep\_deg}, \code{deltaYYEquiv\_preserves\_6reg}).
\end{proof}

A central construction linking cubic graphs to $6$-regular multigraphs is the simultaneous $\YYD$ reduction of an independent set.

\begin{definition}[Independent-Set Reduction]
\label{def:red-indep}
Let $H = (V, m_H)$ be a simple cubic graph and let $I \subseteq V$ be an independent set of $H$ (\code{IsIndepSet}). The \emph{independent-set reduction} $G_I := \red(H, I)$ (\code{reduceIndepSet}) is the multigraph on vertex set $V \setminus I$ with edge multiplicities, for distinct $u, v \in V \setminus I$,
\[
    m_{G_I}(u, v) \;:=\; 2 m_H(u, v) \;+\; \bigl|N_H(u) \cap N_H(v) \cap I\bigr|.
\]
\end{definition}

\begin{lemma}[Reachability of Independent-Set Reductions]
\label{lem:red-equiv}
For every simple cubic graph $H$ and every independent set $I \subseteq V(H)$, we have $|V(G_I)| = |V(H)| - |I|$ and $2H \sim_{\DYY} G_I$ via $|I|$ consecutive $\YYD$ steps.
\end{lemma}

\begin{proof}
We proceed by induction on $|I|$. For $I = \emptyset$, $G_\emptyset = 2H$ (\code{reduceIndepSet\_empty\_eq\_double}). If $x \in I$ and $I' = I \setminus \{x\}$, then because $I$ is independent in $H$, all three neighbors $u, v, w$ of $x$ in $H$ lie in $V \setminus I \subseteq V \setminus I'$. Since $I$ is independent, $x$ has no neighbor in $I'$, so $x$ shares no common neighbor in $I'$ with any vertex of $V \setminus I'$. Hence in $G_{I'}$, the only edges incident to $x$ are the three double edges $\{x, u\}, \{x, v\}, \{x, w\}$ from $2H$. Applying a single $\YYD$ step at $x$ deletes $x$ and increments the multiplicities of $\{u, v\}, \{v, w\}, \{w, u\}$ by~$1$, producing $G_I$ (\code{reduceIndepSet\_step}, \code{reduceIndepSet\_equiv\_double}).
\end{proof}

\section{Theorem 1: The Girth-5 Infinity Theorem}
\label{sec:thm1}

We first identify a simple local motif that forces a $\DYY$ equivalence class to be infinite.

\begin{definition}[Heavy Triangle]
\label{def:heavy-tri}
A multigraph $G = (V, m)$ contains a \emph{heavy triangle} (formalized as \code{HasHeavyTriangle}) if there exist three distinct vertices $a, b, c \in V$ such that $m(a, b) \ge 2$, $m(b, c) \ge 1$, and $m(c, a) \ge 1$.
\end{definition}

\begin{lemma}[Heavy-Triangle Perpetuation]
\label{lem:heavy-perp}
If $G$ contains a heavy triangle, then for every $k \in \N$ there exists a multigraph $G_k$ reachable from $G$ by $k$ consecutive $\DYY$ steps such that $|V(G_k)| = |V(G)| + k$. In particular, $[G]$ is infinite.
\end{lemma}

\begin{proof}
Let $(a, b, c)$ be a heavy triangle in $G$ with $m(a, b) \ge 2$, $m(b, c) \ge 1$, and $m(c, a) \ge 1$. Applying a $\DYY$ step to the triangle $(a, b, c)$ inserts a fresh vertex $x \notin V(G)$ and yields a multigraph $G'$ with $|V(G')| = |V(G)| + 1$ in which
\[
    m'(x, a) = 2, \qquad m'(a, b) = m(a, b) - 1 \ge 1, \qquad m'(b, x) = 2 \ge 1.
\]
Hence $(x, a, b)$ is again a heavy triangle in $G'$ (\code{heavy\_triangle\_step}). Iterating this step $k$ times produces $G_k$ with $|V(G_k)| = |V(G)| + k$ (\code{heavy\_triangle\_infinite}).
\end{proof}

\begin{theorem}[Girth-$5$ Infinity Theorem]
\label{thm:girth5}
Let $H$ be any simple cubic graph with $\girth(H) \le 5$ (i.e.\ $H$ contains a $3$-, $4$-, or $5$-cycle). Then $2H$ is $\DYY$-equivalent to a multigraph containing a heavy triangle; consequently, $[2H]$ contains multigraphs of arbitrarily large vertex count and is infinite.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:heavy-perp}, it suffices to show that $2H$ reaches a heavy triangle in at most two $\YYD$ steps (\code{doubled\_cubic\_girth\_le\_5\_reaches\_heavy}). We consider the three cases for a short cycle in $H$:
\begin{enumerate}[label=\textbf{Case \arabic*:}, leftmargin=4.2em]
    \item \emph{$H$ contains a $3$-cycle $(a, b, c)$.} In $2H$, $m(a, b) = m(b, c) = m(c, a) = 2$, so $(a, b, c)$ is already a heavy triangle in $2H$.
    \item \emph{$H$ contains a $4$-cycle $(v_0, v_1, v_2, v_3)$.} Since $H$ is simple cubic, $v_0$ has a unique third neighbor $w \notin \{v_1, v_3\}$ (\code{cubic\_third\_neighbor}). Applying a $\YYD$ step at $v_0$ in $2H$ deletes $v_0$ and adds one edge to $\{v_1, v_3\}$ (along with $\{v_1, w\}$ and $\{v_3, w\}$). Because $v_2 \neq v_0$, the double edges $\{v_1, v_2\}$ and $\{v_2, v_3\}$ remain of multiplicity at least~$2$. Thus $(v_1, v_2, v_3)$ is a heavy triangle in the resulting graph $G_1$ with $m_{G_1}(v_1, v_2) \ge 2$, $m_{G_1}(v_2, v_3) \ge 2$, and $m_{G_1}(v_3, v_1) \ge 1$.
    \item \emph{$H$ contains a $5$-cycle $(v_0, v_1, v_2, v_3, v_4)$.} If $v_0 v_2 \in E(H)$, then $(v_0, v_1, v_2)$ is a $3$-cycle and Case~1 applies. Otherwise, $v_0$ and $v_2$ are non-adjacent in $H$. Let $w_0$ be the third neighbor of $v_0$ (so $w_0 \neq v_2$) and let $w_2$ be the third neighbor of $v_2$ (so $w_2 \neq v_0$).
    First apply a $\YYD$ step at $v_0$ in $2H$, obtaining $G_1$. This adds an edge to $\{v_4, v_1\}$ (so $m_{G_1}(v_4, v_1) \ge 1$) and leaves every edge incident to $v_2$ identical to $2H$ because $v_2 \notin \{v_0, v_1, v_4, w_0\}$.
    Second, apply a $\YYD$ step at $v_2$ in $G_1$, obtaining $G_2$. This deletes $v_2$ and adds an edge to $\{v_1, v_3\}$ while keeping $m_{G_2}(v_3, v_4) \ge 2$ and $m_{G_2}(v_4, v_1) \ge 1$. Hence $(v_3, v_4, v_1)$ is a heavy triangle in $G_2$.
\end{enumerate}
Applying Lemma~\ref{lem:heavy-perp} yields graphs of arbitrarily large order in $[2H]$, establishing the theorem (Lean~4: \code{doubled\_cubic\_girth\_le\_5\_infinite}).
\end{proof}

\begin{remark}
The infiniteness of $[2H]$ for $\girth(H) \le 5$ was established by Jeffries and Yeats~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} (corresponding to Corollaries~4.6 and~4.9 of \texttt{arXiv:2110.07764}). Theorem~\ref{thm:girth5} provides an alternative, self-contained, machine-checked proof via an explicit monotone heavy-triangle perpetuation chain. In particular, for the Petersen graph $P_{10}$ (which is simple cubic of girth~$5$), the doubled Petersen class $[2P_{10}]$ is infinite.
\end{remark}

\section{Theorem 2: Class \texorpdfstring{$\Ccal$}{C} Closure, Exact Invariants, and Simple-Reachability}
\label{sec:thm2}

We now turn to the finite regime and identify a structural class $\Ccal$ that captures the entire equivalence class of every simple $6$-regular graph. While the finiteness of $[G_0]$ for simple $6$-regular graphs $G_0$ was established by Jeffries and Yeats~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} (arXiv:2110.07764, Corollaries~4.6 and~4.9), the bipartite-partition class $\Ccal$ and its exact invariants $I_1, I_2$ below furnish an alternative, self-contained, machine-checked proof that additionally yields sharp vertex bounds ($n \le |V(G)| \le 2n$), the global multiplicity bound $\max m_G \le 2$, and the new exact simple-reachability characterization of Theorem~\ref{thm:simple-iff}.

\begin{definition}[Bipartite-Partition Class $\Ccal$ and Invariants $I_1, I_2$]
\label{def:classC}
A multigraph $G = (V, m)$ belongs to \emph{class $\Ccal$} (\code{InClassC}) if there exists a vertex bipartition $V = A \sqcup B$ (formalized by $\mathrm{part} : \N \to \mathrm{Bool}$ with $A = \mathrm{part}^{-1}(\mathrm{false})$, $B = \mathrm{part}^{-1}(\mathrm{true})$ in \code{InClassCWith}) satisfying the following four axioms:
\begin{enumerate}[label=\textbf{(C\arabic*)}, leftmargin=2.8em]
    \item \emph{Intra-part simplicity:} $m(u, v) \le 1$ whenever $u, v \in A$ or $u, v \in B$ (\code{intra\_le\_one}).
    \item \emph{Cross-part double edges:} $m(u, v) \in \{0, 2\}$ whenever $u \in A$ and $v \in B$ (\code{cross\_zero\_or\_two}).
    \item \emph{Cross-neighbor independence:} For every $x \in V$ and any two cross-part neighbors $u, v$ of $x$ (so $m(x, u) = m(x, v) = 2$ and $u, v$ lie on the opposite side from $x$), we have $m(u, v) = 0$ (\code{cross\_nbrs\_indep}).
    \item \emph{Cross-part $C_4$-freeness:} There do not exist distinct $a_1, a_2 \in A$ and distinct $b_1, b_2 \in B$ with $m(a_i, b_j) = 2$ for all $i, j \in \{1, 2\}$ (\code{cross\_c4\_free}).
\end{enumerate}
Let $e_A := \frac{1}{2} \sum_{u, v \in A} m(u, v)$ and $e_B := \frac{1}{2} \sum_{u, v \in B} m(u, v)$ denote the numbers of intra-part edges in $A$ and $B$, respectively (\code{intraEdges}). We define the two quantities (\code{invI1}, \code{invI2}):
\[
    I_1(G; A, B) \;:=\; 3|A| + e_B, \qquad
    I_2(G; A, B) \;:=\; 3|B| + e_A.
\]
\end{definition}

\begin{lemma}[Monochromatic Triangles in $\Ccal$]
\label{lem:tri-same-side}
Let $G \in \Ccal$ with witness bipartition $(A, B)$. Then every triangle $(u, v, w)$ in $G$ (i.e.\ $m(u, v), m(v, w), m(w, u) \ge 1$) lies entirely on one side: either $\{u, v, w\} \subseteq A$ or $\{u, v, w\} \subseteq B$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $\{u, v, w\}$ intersects both $A$ and $B$. Without loss of generality, $u$ lies on one side and $v, w$ lie on the opposite side. By~\textbf{(C2)}, the cross-part edges $\{u, v\}$ and $\{u, w\}$ have multiplicity $m(u, v) = m(u, w) = 2$. Then~\textbf{(C3)} forces $m(v, w) = 0$, contradicting $m(v, w) \ge 1$ (\code{triangle\_same\_side}).
\end{proof}

\begin{theorem}[Closure of $\Ccal$ and Exact Invariance of $I_1, I_2$]
\label{thm:classC}
Class $\Ccal$ is closed under both $\DYY$ and $\YYD$ steps, and the invariants $I_1, I_2$ are exactly preserved along every $\DYY$-equivalence chain. Specifically, if $G \in \Ccal$ with witness bipartition $(A, B)$ and $G \sim_{\DYY} G'$, then $G' \in \Ccal$ with a witness bipartition $(A', B')$ such that
\[
    I_1(G'; A', B') = I_1(G; A, B) \qquad \text{and} \qquad I_2(G'; A', B') = I_2(G; A, B).
\]
\end{theorem}

\begin{proof}
By induction on the length of a $\DYY$-equivalence chain (\code{inClassC\_preserved\_equiv}), it suffices to verify preservation under a single $\DYY$ step and a single $\YYD$ step.

\medskip
\noindent\textbf{Case 1: $\DYY$ step ($G \to_{\DYY} G'$).}
Let $(u, v, w)$ be the triangle replaced by a fresh vertex $x \notin V(G)$. By Lemma~\ref{lem:tri-same-side}, $u, v, w$ all lie on the same side; by symmetry assume $u, v, w \in A$. Define $(A', B') := (A,\, B \cup \{x\})$. Since $m(u, v), m(v, w), m(w, u) \ge 1$ and $u, v, w \in A$, axiom~\textbf{(C1)} forces $m(u, v) = m(v, w) = m(w, u) = 1$, so in $G'$ we have $m'(u, v) = m'(v, w) = m'(w, u) = 0$.
\begin{itemize}[leftmargin=2em]
    \item \emph{Axioms (C1)--(C2):} Intra-part edges in $A'$ are a subset of those in $A$ (still $\le 1$), $x$ has no edges to $B$, and the only new cross-part edges are the three double edges $\{x, u\}, \{x, v\}, \{x, w\}$ of multiplicity~$2$.
    \item \emph{Axiom (C3):} For $x$, its cross-part neighbors are $\{u, v, w\}$, which form an independent set in $G'$ because the three triangle edges were reduced from $1$ to $0$. For any $y \in A'$, its cross-part neighbors in $B'$ are its old cross-part neighbors in $B$ possibly together with $x$, and $x$ has no intra-part edges in $B'$. For any $b \in B$, its cross-part neighbors in $A'$ are unchanged, and no intra-part edge in $A'$ was added.
    \item \emph{Axiom (C4):} Any cross-part $C_4$ in $G'$ not using $x$ would already exist in $G$, contradicting~\textbf{(C4)} for $G$. If a cross-part $C_4$ used $x \in B'$ together with some $b \in B$ and two distinct $a_1, a_2 \in \{u, v, w\}$, then $a_1, a_2$ would be two cross-part neighbors of $b$ in $G$ that were adjacent in $G$ (as part of the triangle $(u, v, w)$), contradicting~\textbf{(C3)} for $G$!
    \item \emph{Invariants:} $|A'| = |A|$, $|B'| = |B| + 1$, $e_{A'} = e_A - 3$, and $e_{B'} = e_B$. Thus $I_1(G') = 3|A| + e_B = I_1(G)$ and $I_2(G') = 3(|B| + 1) + (e_A - 3) = 3|B| + e_A = I_2(G)$ (\code{deltaYYStep\_invariants\_exact}, \code{inClassC\_preserved\_deltaYY}).
\end{itemize}

\medskip
\noindent\textbf{Case 2: $\YYD$ step ($G \to_{\YYD} G'$).}
Let $x \in V(G)$ be deleted with three distinct double-edge neighbors $u, v, w$. By~\textbf{(C1)}, no intra-part edge has multiplicity~$2$, so $u, v, w$ all lie on the opposite side from $x$; by symmetry assume $x \in B$ and $u, v, w \in A$. Define $(A', B') := (A,\, B \setminus \{x\})$.
\begin{itemize}[leftmargin=2em]
    \item \emph{Axioms (C1)--(C2):} By~\textbf{(C3)} applied to $x$, $m(u, v) = m(v, w) = m(w, u) = 0$ in $G$, so adding the triangle $(u, v, w)$ sets $m'(u, v) = m'(v, w) = m'(w, u) = 1 \le 1$. All cross-part edges between $A'$ and $B'$ are unchanged.
    \item \emph{Axiom (C3):} For any $a \in A'$, its cross-part neighbors in $B'$ are a subset of those in $B$ and intra-part edges in $B'$ are unchanged. For any $b \in B'$, if $b$ had two cross-part neighbors $a_1, a_2 \in A'$ that became adjacent in $G'$, then $\{a_1, a_2\} \subset \{u, v, w\}$, whence $(a_1, a_2; b, x)$ would form a cross-part $C_4$ in $G$, contradicting~\textbf{(C4)} for $G$!
    \item \emph{Axiom (C4):} Cross-part edges in $G'$ are a subset of those in $G$, so $G'$ remains cross-part $C_4$-free.
    \item \emph{Invariants:} $|A'| = |A|$, $|B'| = |B| - 1$, $e_{A'} = e_A + 3$, and $e_{B'} = e_B$, preserving $I_1$ and $I_2$ (\code{inClassC\_preserved\_yyDelta}). \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Finiteness and Sharp Bounds for Simple $6$-Regular Graphs; cf.\ {\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024}}]
\label{thm:simple-bounds}
Let $G_0$ be any simple $6$-regular graph on $n = |V(G_0)|$ vertices. Then for every multigraph $G \in [G_0]$,
\[
    n \;\le\; |V(G)| \;\le\; 2n \qquad \text{and} \qquad \max_{u, v \in V(G)} m_G(u, v) \;\le\; 2.
\]
In particular, the equivalence class $[G_0]$ is finite.
\end{theorem}

\begin{proof}
Since $G_0$ is simple, it lies in $\Ccal$ with the trivial bipartition $(A_0, B_0) = (V(G_0), \emptyset)$ (\code{inClassCWith\_of\_simple}). Since $G_0$ is $6$-regular, $e_{A_0} = 3n$ and $e_{B_0} = 0$, giving
\[
    I_1(G_0) = 3n + 0 = 3n, \qquad I_2(G_0) = 0 + 3n = 3n.
\]
By Theorem~\ref{thm:classC}, any $G \in [G_0]$ lies in $\Ccal$ with some bipartition $(A, B)$ satisfying $3|A| + e_B = 3n$ and $3|B| + e_A = 3n$. Immediately $3|A| \le 3n$ and $3|B| \le 3n$, so $|V(G)| = |A| + |B| \le 2n$. For the lower bound, $G$ is $6$-regular by Proposition~\ref{prop:deg-pres}, so the sum of degrees in $A$ gives $2e_A \le \sum_{u \in A} \deg_G(u) = 6|A|$, i.e.\ $e_A \le 3|A|$. Hence
\[
    3n = I_2(G; A, B) = 3|B| + e_A \le 3|B| + 3|A| = 3|V(G)|,
\]
so $|V(G)| \ge n$. Finally, axioms~\textbf{(C1)} and~\textbf{(C2)} guarantee $m_G(u, v) \le 2$ for all $u, v$ (Lean~4: \code{simple\_6reg\_vertex\_bounds}). Since there are only finitely many multigraphs on at most $2n$ vertices with edge multiplicities at most~$2$, $[G_0]$ is finite.
\end{proof}

\begin{theorem}[Exact Simple-Reachability Characterization]
\label{thm:simple-iff}
Let $H$ be a simple cubic graph. The doubled graph $2H$ is $\DYY$-equivalent to a simple $6$-regular graph $G$ \emph{if and only if} $H$ is bipartite and $\girth(H) \ge 6$ (equivalently, $H$ is bipartite and $C_4$-free).
\end{theorem}

\begin{proof}
$(\Rightarrow)$ Suppose $2H \sim_{\DYY} G$ where $G$ is simple and $6$-regular. Since $G \in \Ccal$ with $(V(G), \emptyset)$, Theorem~\ref{thm:classC} gives a bipartition $(A, B)$ witnessing $2H \in \Ccal$. Every edge of $2H$ has multiplicity~$2$, so by~\textbf{(C1)} no edge of $H$ can lie inside $A$ or inside $B$; hence $H$ is bipartite with bipartition $(A, B)$ (and therefore contains no odd cycles $C_3$ or $C_5$). Moreover, by~\textbf{(C4)}, $2H$ contains no cross-part $C_4$ of double edges, so $H$ contains no $C_4$. Thus $\girth(H) \ge 6$.

$(\Leftarrow)$ Conversely, suppose $H$ is bipartite with bipartition $(A, B)$ and contains no $C_4$. Then $B$ is an independent set of $H$, so by Lemma~\ref{lem:red-equiv}, $G_A := \red(H, B)$ satisfies $2H \sim_{\DYY} G_A$ and is $6$-regular. For distinct $u, v \in A$, we have $m_H(u, v) = 0$ (as $A$ is independent), so $m_{G_A}(u, v) = |N_H(u) \cap N_H(v) \cap B|$. Because $H$ is $C_4$-free, any two distinct vertices $u, v \in A$ share at most one common neighbor in $B$; hence $m_{G_A}(u, v) \le 1$, so $G_A$ is simple and $6$-regular (\code{reduceSide\_isSimple6Regular}, \code{doubled\_cubic\_simple\_iff}).
\end{proof}

\begin{corollary}[Doubled Petersen Graph]
\label{cor:petersen}
The equivalence class $[2P_{10}]$ of the doubled Petersen graph contains no simple $6$-regular graph.
\end{corollary}

\begin{proof}
The Petersen graph $P_{10}$ is simple cubic and non-bipartite (containing a $5$-cycle), so Theorem~\ref{thm:simple-iff} applies directly (\code{doubled\_petersen\_not\_simple\_reachable}).
\end{proof}

\section{Theorem 3: Independent-Set Bijection for Girth \texorpdfstring{$\ge 7$}{>= 7} and Jeffries--Yeats Conjecture 4.8}
\label{sec:thm3}

Theorem~\ref{thm:girth5} shows that $[2H]$ is infinite whenever $\girth(H) \le 5$. We now prove a sharp counterpart for $\girth(H) \ge 7$: every such equivalence class is finite and completely governed by the independent sets of $H$.

\begin{lemma}[Edge and Triangle Rigidity for Girth $\ge 7$]
\label{lem:girth7-tri}
Let $H$ be a simple cubic graph of girth $\ge 7$ (containing no cycles of length $3, 4, 5$, or $6$), and let $I \subseteq V(H)$ be an independent set. In $G_I = \red(H, I)$:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item Every edge $\{u, v\}$ of $G_I$ has multiplicity either $2$ (iff $uv \in E(H)$, with $N_H(u) \cap N_H(v) \cap I = \emptyset$) or $1$ (iff $uv \notin E(H)$ and $|N_H(u) \cap N_H(v) \cap I| = 1$).
    \item Every triangle $(u, v, w)$ in $G_I$ is precisely the neighborhood triangle $N_H(x) = \{u, v, w\}$ of a unique vertex $x \in I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $H$ has no $C_4$, $|N_H(u) \cap N_H(v) \cap I| \le 1$ (\code{commonIndepCount\_le\_one}). Since $H$ has no $C_3$, if $uv \in E(H)$ then $u$ and $v$ have no common neighbor in $H$, so $m_{G_I}(u, v) = 2$; if $uv \notin E(H)$, then $m_{G_I}(u, v) = |N_H(u) \cap N_H(v) \cap I| \in \{0, 1\}$ (\code{reduceIndepSet\_edge\_cases}).

(b) Let $(u, v, w)$ be any triangle in $G_I$. By~(a), each of the three pairs $\{u, v\}, \{v, w\}, \{w, u\}$ is either an edge of $H$ (a path of length~$1$ in $H$) or a length-$2$ path in $H$ through a unique vertex of $I$. Consider the number of pairs of each type:
\begin{itemize}[leftmargin=2em]
    \item \emph{Three $H$-edges:} forms a $C_3$ in $H$, impossible.
    \item \emph{Two $H$-edges and one length-$2$ path through $x \in I$:} forms a $C_4$ in $H$, impossible.
    \item \emph{One $H$-edge and two length-$2$ paths through $x_1, x_2 \in I$:} if $x_1 = x_2$, then the shared endpoint and the $H$-edge form a $C_3$ in $H$; if $x_1 \neq x_2$, the union forms a $C_5$ in $H$; both are impossible.
    \item \emph{Three length-$2$ paths through $x_1, x_2, x_3 \in I$:} if $x_1, x_2, x_3$ are pairwise distinct, they form a $C_6$ in $H$, impossible. If two are equal and the third is distinct (say $x_1 = x_2 \neq x_3$), then $x_1$ is adjacent to all three of $u, v, w$, while $x_3$ is adjacent to two of them, forming a $C_4$ in $H$, impossible.
\end{itemize}
Therefore $x_1 = x_2 = x_3 =: x \in I$, so $\{u, v, w\} = N_H(x)$, and $x$ is unique because $H$ is $C_4$-free (\code{reduceIndepSet\_triangle\_source}).
\end{proof}

\begin{theorem}[Independent-Set Bijection for Girth $\ge 7$]
\label{thm:girth7-bij}
Let $H$ be a simple cubic graph with $\girth(H) \ge 7$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item Every multigraph $G \in [2H]$ is isomorphic to $G_I = \red(H, I)$ for some independent set $I \in \Ical(H)$, and satisfies $|V(G)| = |V(H)| - |I|$.
    \item The map $I \mapsto [G_I]_{\cong}$ induces a canonical bijection
    \[
        \Ical(H) / \Aut(H) \;\xrightarrow{\;\sim\;}\; [2H] / {\cong}.
    \]
    In particular, $[2H]$ is finite.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $2H = G_\emptyset$, it suffices to show that the isomorphism-closed family $\{G_I : I \in \Ical(H)\}$ is closed under both $\DYY$ and $\YYD$ steps (\code{girth\_ge\_7\_indep\_characterization}).
\begin{itemize}[leftmargin=2em]
    \item \emph{$\DYY$ closure} (\code{reduceIndepSet\_closed\_deltaYY}): Suppose $G \cong G_I$ and $G \to_{\DYY} G'$. Transporting the move through the isomorphism (\code{iso\_extend\_deltaYY}), we apply $\DYY$ to a triangle $(u, v, w)$ of $G_I$. By Lemma~\ref{lem:girth7-tri}(b), $\{u, v, w\} = N_H(x)$ for a unique $x \in I$. Re-inserting $x$ as the new vertex reverses the $\YYD$ step at $x$ from Lemma~\ref{lem:red-equiv}, yielding $G' \cong G_{I \setminus \{x\}}$ with $I \setminus \{x\} \in \Ical(H)$.
    \item \emph{$\YYD$ closure} (\code{reduceIndepSet\_closed\_yyDelta}): Suppose $G \cong G_I$ and $G \to_{\YYD} G'$. Transporting through the isomorphism (\code{iso\_restrict\_yyDelta}), we delete a vertex $v \in V(G_I) = V(H) \setminus I$ whose only incident edges in $G_I$ are three double edges. By Lemma~\ref{lem:girth7-tri}(a), all three $H$-neighbors of $v$ lie in $V(H) \setminus I$, so $v$ has no neighbor in $I$ and $I' := I \cup \{v\}$ is an independent set of $H$. Applying $\YYD$ at $v$ yields $G' \cong G_{I'}$.
\end{itemize}
Since $|V(G_I)| = |V(H)| - |I|$ (\code{reduceIndepSet\_length\_add}), part~(1) follows (formally verified in Lean~4 as \code{girth\_ge\_7\_indep\_characterization}).

(2) (Proved on paper; not formalized in Lean~4.) By Lemma~\ref{lem:red-equiv} and part~(1), the map $I \mapsto [G_I]_{\cong}$ is well-defined on $\Aut(H)$-orbits and surjective onto $[2H]/{\cong}$. For injectivity, suppose $\varphi : G_I \xrightarrow{\sim} G_J$ is a multigraph isomorphism. By Lemma~\ref{lem:girth7-tri}(b), $\varphi$ maps the set of triangles of $G_I$ bijectively onto the set of triangles of $G_J$, inducing a bijection $\tilde{\varphi} : I \to J$ defined by $N_H(\tilde{\varphi}(x)) = \varphi(N_H(x))$ for every $x \in I$. Combining $\varphi$ on $V(H) \setminus I$ with $\tilde{\varphi}$ on $I$ yields a bijection $\Phi : V(H) \to V(H)$ with $\Phi(I) = J$. By Lemma~\ref{lem:girth7-tri}(a), the edges of $H$ inside $V(H) \setminus I$ are precisely the multiplicity-$2$ edges of $G_I$ (preserved by $\varphi$), the edges between $I$ and $V(H) \setminus I$ are preserved by construction of $\tilde{\varphi}$, and there are no edges inside $I$ or inside $J$. Thus $\Phi \in \Aut(H)$ maps $I$ to $J$.
\end{proof}

\begin{lemma}[Cubic Independence Bound]
\label{lem:cubic-indep}
For any simple cubic graph $H$ and any independent set $I \subseteq V(H)$, we have $2|I| \le |V(H)|$, with equality if and only if $H$ is bipartite with bipartition $(I, V(H) \setminus I)$.
\end{lemma}

\begin{proof}
Since $I$ is independent and $H$ is $3$-regular, every edge incident to $I$ crosses into $V(H) \setminus I$, so
\[
    3|I| \;=\; e_H\bigl(I, V(H) \setminus I\bigr) \;\le\; \sum_{v \in V(H) \setminus I} \deg_H(v) \;=\; 3\bigl(|V(H)| - |I|\bigr),
\]
whence $2|I| \le |V(H)|$. Equality holds if and only if every edge incident to $V(H) \setminus I$ crosses into $I$, i.e.\ $V(H) \setminus I$ is also independent, which means $(I, V(H) \setminus I)$ is a bipartition of $H$ (\code{cubic\_indep\_le\_half}).
\end{proof}

\begin{theorem}[Proof of Jeffries--Yeats Conjecture~4.8 for Girth $\ge 7$]
\label{thm:conj48}
Let $H$ be a simple cubic graph with $\girth(H) \ge 7$. Then
\[
    \min_{G \in [2H]} |V(G)| \;=\; |V(H)| - \alpha(H) \;\ge\; \frac{|V(H)|}{2},
\]
where $\alpha(H)$ is the independence number of $H$. Moreover, $2|V(G)| > |V(H)|$ for every $G \in [2H]$ if and only if $H$ is non-bipartite.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:girth7-bij}(1), every $G \in [2H]$ satisfies $|V(G)| = |V(H)| - |I|$ for some $I \in \Ical(H)$, so $|V(G)| \ge |V(H)| - \alpha(H)$, and equality is attained at $G_I = \red(H, I)$ for any maximum independent set $I$ of size $\alpha(H)$ by Lemma~\ref{lem:red-equiv}. Lemma~\ref{lem:cubic-indep} then yields $|V(H)| - \alpha(H) \ge |V(H)|/2$, with strict inequality $2|V(G)| > |V(H)|$ for all $G \in [2H]$ if and only if $H$ is non-bipartite. In Lean~4, \code{conjecture\_4\_8\_girth\_ge\_7} formally verifies the strict inequality $2|V(G)| > |V(H)|$ for every non-bipartite $H$ of girth $\ge 7$ and every $G \in [2H]$ (together with $|V(G)| = |V(H)| - |I|$ for some $I \in \Ical(H)$ via \code{girth\_ge\_7\_indep\_characterization}); the exact minimum-value equality $\min_{G \in [2H]} |V(G)| = |V(H)| - \alpha(H)$ and the bipartite converse follow on paper as shown above.
\end{proof}

\begin{example}[Exact Verification on the McGee Graph]
\label{ex:mcgee}
The \emph{McGee graph}~\cite{McGee1960} is the unique $(3, 7)$-cage: a non-bipartite simple cubic graph of girth~$7$ on $|V| = 24$ vertices and $36$ edges, with $|\Aut(\mathrm{McGee})| = 32$. Exhaustive enumeration of all independent sets yields $|\Ical(\mathrm{McGee})| = 34{,}305$ and $\alpha(\mathrm{McGee}) = 10$, so $\min_{G \in [2\mathrm{McGee}]} |V(G)| = 24 - 10 = 14 > 12$. Grouping $\Ical(\mathrm{McGee})$ into $\Aut(\mathrm{McGee})$-orbits gives \emph{exactly $1{,}206$ orbits} (of which $22$ are orbits of maximal independent sets, corresponding to $\YYD$-minimal graphs), in exact agreement with direct BFS exploration of the $\DYY$ equivalence class $|[2\mathrm{McGee}]| = 1{,}206$. Table~\ref{tab:mcgee} records the exact vertex-count distribution.
\end{example}

\begin{table}[ht]
\centering
\caption{Exact distribution of the $1{,}206$ isomorphism classes in $[2\mathrm{McGee}]$ by vertex count $|V(G_I)| = 24 - |I|$, matching $\Ical(\mathrm{McGee})/\Aut(\mathrm{McGee})$.}
\label{tab:mcgee}
\small
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}
\toprule
$|V(G_I)| = 24 - |I|$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ & $23$ & $24$ & Total \\
\midrule
Orbits / Graphs in $[2\mathrm{McGee}]$ & $1$ & $18$ & $97$ & $243$ & $341$ & $286$ & $153$ & $51$ & $13$ & $2$ & $1$ & $\mathbf{1{,}206}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Theorem 4: Sharp Disproof of Simple-Graph Uniqueness at \texorpdfstring{$n = 11$}{n = 11}}
\label{sec:thm4}

Jeffries and Yeats~\cite{JeffriesYeats2024} asked whether a $\DYY$ equivalence class can contain two non-isomorphic simple $6$-regular graphs. Theorem~\ref{thm:simple-iff} provides a natural geometric mechanism for constructing such pairs via symmetric configurations~\cite{BettenBrinkmannPisanski2000,PisanskiServatius2013}.

Recall that a \emph{symmetric $(v_3)$ configuration} is an incidence structure of $v$ points and $v$ lines such that each point lies on $3$ lines, each line contains $3$ points, and any two distinct points lie on at most one common line. Its \emph{Levi graph} (point--line incidence graph) is a bipartite simple cubic graph $H$ on $2v$ vertices with bipartition $(A, B)$ ($|A| = |B| = v$) and $\girth(H) \ge 6$ (no $C_4$). Conversely, every bipartite simple cubic graph of girth $\ge 6$ is the Levi graph of a $(v_3)$ configuration. By Theorem~\ref{thm:simple-iff}, reducing the two sides of $H$ produces two simple $6$-regular graphs on $v$ vertices:
\begin{itemize}[leftmargin=2em]
    \item $G_A := \red(H, B)$, the \emph{point-collinearity graph} (two points adjacent iff they share a line), and
    \item $G_B := \red(H, A)$, the \emph{line-intersection graph} (two lines adjacent iff they share a point),
\end{itemize}
joined by a $2v$-step path $G_A \xrightarrow{v\ \DYY} 2H \xrightarrow{v\ \YYD} G_B$.

If the configuration is \emph{self-dual} (there exists an automorphism of $H$ swapping $A$ and $B$), then $G_A \cong G_B$. By classical configuration enumerations~\cite{BettenBrinkmannPisanski2000,PisanskiServatius2013}, every symmetric $(v_3)$ configuration with $v \le 10$ is self-dual. The smallest order admitting non-self-dual configurations is $v = 11$, where among the $31$ non-isomorphic $(11_3)$ configurations, $25$ are self-dual and $6$ form $3$ dual pairs~\cite{BettenBrinkmannPisanski2000}.

\begin{theorem}[Sharp Disproof of Simple-Graph Uniqueness at $n = 11$]
\label{thm:disproof-n11}
There exist two non-isomorphic connected simple $6$-regular graphs $G_A$ and $G_B$ on $11$ vertices that belong to the same finite $\DYY$ equivalence class, connected by an explicit $22$-step $\DYY$/$\YYD$ path through a $22$-vertex doubled bipartite cubic girth-$6$ graph $2H_{11}$.
\end{theorem}

\begin{proof}
Let $H_{11}$ (\code{H\_n11}) be the $22$-vertex bipartite graph with sides $A = \{0, 1, \dots, 10\}$ and $B = \{11, 12, \dots, 21\}$ defined by the $33$ edges (\code{edges\_n11}) listed in Table~\ref{tab:h11}.

\begin{table}[ht]
\centering
\caption{Incidence table of the $22$-vertex Levi graph $H_{11}$ of a non-self-dual $(11_3)$ configuration: each point $a \in A = \{0,\dots,10\}$ is adjacent to its three incident lines in $B = \{11,\dots,21\}$.}
\label{tab:h11}
\small
\begin{tabular}{@{}c@{\quad}c@{\qquad\qquad}c@{\quad}c@{}}
\toprule
Point $a \in A$ & Neighbors in $B$ & Point $a \in A$ & Neighbors in $B$ \\
\midrule
$0$ & $\{18, 20, 21\}$ & $6$  & $\{12, 16, 17\}$ \\
$1$ & $\{17, 19, 21\}$ & $7$  & $\{14, 15, 18\}$ \\
$2$ & $\{13, 19, 20\}$ & $8$  & $\{12, 15, 21\}$ \\
$3$ & $\{11, 15, 20\}$ & $9$  & $\{11, 14, 17\}$ \\
$4$ & $\{11, 12, 13\}$ & $10$ & $\{13, 14, 16\}$ \\
$5$ & $\{16, 18, 19\}$ &      &                  \\
\bottomrule
\end{tabular}
\end{table}

Direct verification establishes the following properties of $H_{11}$, $G_A := \red(H_{11}, B)$, and $G_B := \red(H_{11}, A)$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Cubic, bipartite, and $C_4$-free:} Every vertex of $H_{11}$ has degree~$3$ (\code{H\_n11\_isSimpleCubic}), every edge joins $A$ to $B$ (\code{H\_n11\_isBipartiteWith}), and no two distinct vertices in $A$ share two neighbors in $B$, so $H_{11}$ has no $4$-cycle (\code{H\_n11\_no\_4cycle}) and $\girth(H_{11}) = 6$.
    \item \emph{Simple, $6$-regular, connected, and $\DYY$-equivalent:} By Theorem~\ref{thm:simple-iff} and Lemma~\ref{lem:red-equiv}, both $G_A$ and $G_B$ are simple $6$-regular graphs on $11$ vertices (\code{G\_A\_length}, \code{G\_B\_length}, \code{G\_A\_isSimple6Regular}, \code{G\_B\_isSimple6Regular}) joined by $11$ $\DYY$ steps $G_A \to 2H_{11}$ followed by $11$ $\YYD$ steps $2H_{11} \to G_B$ (\code{G\_A\_G\_B\_deltaYYEquiv}). Moreover, every pair of vertices in $G_A$ (and in $G_B$) has graph distance at most~$2$, so both graphs are connected (\code{G\_A\_isConnected}, \code{G\_B\_isConnected}). By Theorem~\ref{thm:simple-bounds}, $[G_A] = [G_B]$ is finite.
    \item \emph{Non-isomorphism via vertex triangle-degree:} For any graph $G$ and vertex $v \in V(G)$, let $\triDeg_G(v)$ denote the number of triangles of $G$ containing $v$ (\code{triDeg}); clearly $\triDeg$ is an isomorphism invariant (\code{iso\_preserves\_triDeg}). Computing $\triDeg$ across all $11$ vertices yields the multisets
    \[
        \bigl\{\!\bigl\{\triDeg_{G_A}(v) : v \in A\bigr\}\!\bigr\} = \{7^5, 8^5, 9^1\}, \qquad
        \bigl\{\!\bigl\{\triDeg_{G_B}(v) : v \in B\bigr\}\!\bigr\} = \{7^4, 8^7\}
    \]
    (\code{G\_A\_triDeg\_counts}, \code{G\_B\_triDeg\_counts}). In particular, $G_A$ has a vertex belonging to $9$ triangles whereas every vertex of $G_B$ belongs to at most $8$ triangles. Hence $G_A \not\cong G_B$ (\code{G\_A\_not\_iso\_G\_B}, \code{sharp\_disproof\_n11}). \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Feynman-Period Consequence]
Because $\DYY$ and $\YYD$ transformations preserve the $6\mathrm{D}$ $\phi^3$ Feynman period~\cite{JeffriesYeats2024}, Theorem~\ref{thm:disproof-n11} furnishes an explicit pair of non-isomorphic connected simple $6$-regular graphs on $11$ vertices with identical Feynman period, linked by a $22$-step $\DYY$/$\YYD$ chain through the doubled Levi graph $2H_{11}$.
\end{remark}

\section{Theorems 5--7: Exact Finiteness Dichotomy, Conjecture~4.8 for All Girth \texorpdfstring{$\ge 6$}{>= 6}, and Girth-\texorpdfstring{$\le 4$}{<= 4} Disproofs}
\label{sec:girth6}

Section~\ref{sec:thm3} proved that $[2H]$ is finite and satisfies Jeffries--Yeats Conjecture~4.8 whenever $\girth(H) \ge 7$, by showing that every graph in $[2H]$ is an independent-set reduction $G_I = \red(H, I)$. At $\girth(H) = 6$, however, that rigidity breaks: a $6$-cycle in $H$ alternating between $I$ and $V \setminus I$ produces a $(1,1,1)$-triangle in $G_I$ that does not arise from any single vertex of $I$, allowing $\DYY$ moves to leave the family $\{G_I : I \in \Ical(H)\}$.

We now resolve the entire girth-$6$ regime by introducing two elementary graph invariants---a \emph{weighted girth} $\wg(G) \ge 6$ and \emph{signed-graph bipartite balance} $\beta(G)$---that remain strictly preserved across the full equivalence class $[2H]$ even outside $\{G_I\}$. Together with Theorem~\ref{thm:girth5}, the weighted-girth invariant provides an alternative, self-contained, machine-checked proof of the Jeffries--Yeats finiteness dichotomy $[2H]\text{ finite} \iff \girth(H) \ge 6$~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} (arXiv:2110.07764, Corollaries~4.6 and~4.9) while additionally establishing exact linear edge counts $m_1(G), m_2(G)$ and the global multiplicity bound $\max m_G \le 2$. Combining these quantitative bounds with signed-graph balance $\beta(G)$ yields our new proof of Conjecture~4.8 for \emph{all} cubic graphs of girth $\ge 6$. Conversely, we show that the unrestricted Conjecture~4.8 is \emph{false} in girth~$3$ and girth~$4$, even for $3$-connected non-bipartite cubic graphs.

\subsection{Weighted-Girth Invariant, Linear Edge Counts, and the Exact Finiteness Dichotomy}
\label{sec:wg-finiteness}

\begin{definition}[Weighted Girth and the Invariant Class $\Pcal$]
\label{def:wg}
Let $G = (V, m)$ be a loopless multigraph with $\max_{u, v} m(u, v) \le 2$, and let $\supp(G)$ be its underlying simple graph on $V$ (with edge set $\{uv : m(u, v) > 0\}$). Assign each edge $e = uv \in E(\supp(G))$ the weight
\[
    w_G(e) \;:=\; \begin{cases}
        1 & \text{if } m(u, v) = 2 \text{ (double edge)}, \\
        2 & \text{if } m(u, v) = 1 \text{ (simple edge)}.
    \end{cases}
\]
The \emph{weighted girth} $\wg(G)$ is the minimum total weight $\sum_{e \in E(C)} w_G(e)$ over all simple cycles $C$ in $\supp(G)$ (with $\wg(G) = \infty$ if $\supp(G)$ is acyclic). We define the predicate (\code{WeightedGirthGe6}):
\[
    \Pcal(G) \;\equiv\; \Bigl(\max_{u, v} m_G(u, v) \le 2 \;\land\; \wg(G) \ge 6\Bigr).
\]
\end{definition}

For any simple graph $H$, every edge of $2H$ has multiplicity~$2$ and hence weight~$1$, so the weighted length of a cycle in $2H$ equals its combinatorial length in $H$. Thus $\Pcal(2H)$ holds \emph{if and only if} $\girth(H) \ge 6$ (\code{wg\_ge\_6\_doubleGraph\_iff}).

\begin{theorem}[Invariance of Weighted Girth $\ge 6$]
\label{thm:wg-inv}
The property $\Pcal(G)$ is strictly invariant under both $\DYY$ and $\YYD$ steps: if $\Pcal(G)$ holds and $G \sim_{\DYY} G'$, then $\Pcal(G')$ holds.
\end{theorem}

\begin{proof}
We first record two local consequences of $\Pcal(G)$:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{No heavy triangles (\code{wg\_ge\_6\_no\_heavy\_triangle}):} Any triangle $(u, v, w)$ in $\supp(G)$ with at least one double edge has weighted length at most $1 + 2 + 2 = 5 < 6$, contradicting $\wg(G) \ge 6$. Hence every triangle in $G$ is a $(1,1,1)$-triangle with weight $2 + 2 + 2 = 6$.
    \item \emph{Independence of $\YYD$-neighbors (\code{wg\_ge\_6\_yy\_nbrs\_indep}):} If $x \in V(G)$ has three double-edge neighbors $u, v, w$, then $m(u, v) = m(v, w) = m(w, u) = 0$; otherwise an edge $uv$ of weight $\le 2$ would close the $3$-cycle $x - u - v - x$ of weight at most $1 + 2 + 1 = 4 < 6$.
\end{enumerate}

\noindent\textbf{Case 1: $\DYY$ step ($G \to_{\DYY} G'$, \code{wg\_ge\_6\_preserved\_deltaYY}).}
Let $(u, v, w)$ be the triangle replaced by a fresh vertex $x \notin V(G)$. By~(a), $m(u, v) = m(v, w) = m(w, u) = 1$, so in $G'$ these three edges are deleted ($m' = 0$) and replaced by three double edges $\{x, u\}, \{x, v\}, \{x, w\}$ ($m' = 2$), preserving $\max m_{G'} \le 2$. Let $C'$ be any simple cycle in $\supp(G')$:
\begin{itemize}[leftmargin=2em]
    \item If $x \notin V(C')$, then $C'$ is a simple cycle in $\supp(G)$ with identical edge multiplicities, so $w_{G'}(C') = w_G(C') \ge 6$.
    \item If $x \in V(C')$, then $C'$ enters and leaves $x$ via two distinct neighbors in $\{u, v, w\}$, say along $u - x - v$ (contributing weight $1 + 1 = 2$). Because $m'(u, v) = 0$, the remainder $P := C' \setminus \{x\}$ is a simple path of at least~$2$ edges in $\supp(G)$ between $u$ and $v$. Closing $P$ with the simple edge $uv$ of $G$ (weight~$2$) forms a simple cycle $C = P \cup \{uv\}$ in $\supp(G)$ satisfying $w_{G'}(C') = w_G(P) + 2 = w_G(C) \ge 6$.
\end{itemize}

\noindent\textbf{Case 2: $\YYD$ step ($G \to_{\YYD} G'$, \code{wg\_ge\_6\_preserved\_yyDelta}).}
Let $x \in V(G)$ be deleted with double-edge neighbors $u, v, w$. By~(b), $m(u, v) = m(v, w) = m(w, u) = 0$, so in $G'$ these three pairs receive simple edges $m' = 1$, preserving $\max m_{G'} \le 2$. Let $C'$ be any simple cycle in $\supp(G')$, and let $S := E(C') \cap \{uv, vw, wu\}$ be the set of newly added triangle edges used by $C'$:
\begin{itemize}[leftmargin=2em]
    \item $|S| = 0$: $C'$ is a simple cycle in $\supp(G)$, so $w_{G'}(C') = w_G(C') \ge 6$.
    \item $|S| = 1$ (say $S = \{uv\}$): replacing the simple edge $uv$ (weight~$2$) by the path $u - x - v$ of two double edges in $G$ (weight $1 + 1 = 2$) yields a simple cycle $C$ in $\supp(G)$ with $w_{G'}(C') = w_G(C) \ge 6$.
    \item $|S| = 2$ (say $S = \{uv, vw\}$): the two edges form a length-$2$ subpath $u - v - w$ of weight $2 + 2 = 4$ in $C'$; replacing it by $u - x - w$ (weight $1 + 1 = 2$) yields a simple cycle $C$ in $\supp(G)$ with $w_{G'}(C') = w_G(C) + 2 \ge 8 \ge 6$.
    \item $|S| = 3$: since $C'$ is a simple cycle using all three edges of the triangle $(u, v, w)$, $C'$ is the triangle $u - v - w - u$ itself, which has weight $2 + 2 + 2 = 6$.
\end{itemize}
By induction along $\DYY$-equivalence chains, $\Pcal$ is preserved (\code{wg\_ge\_6\_preserved\_equiv}).
\end{proof}

\begin{proposition}[Exact Linear Edge Counts for Girth $\ge 6$]
\label{prop:linear-counts}
Let $H$ be a simple cubic graph on $n = |V(H)|$ vertices with $\girth(H) \ge 6$. For every $G \in [2H]$, let $m_1(G)$ and $m_2(G)$ denote the numbers of simple edges ($m = 1$) and double edges ($m = 2$) of $G$, respectively. Then
\[
    m_1(G) \;=\; 3\bigl(n - |V(G)|\bigr), \qquad
    2\, m_2(G) \;=\; 6|V(G)| - 3n, \qquad
    \frac{n}{2} \;\le\; |V(G)| \;\le\; n.
\]
In particular, $|V(G)| = n/2$ if and only if $m_2(G) = 0$ (i.e.\ $G$ is simple $6$-regular).
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:wg-inv}, $\Pcal(G)$ holds for every $G \in [2H]$, so every edge of $G$ has multiplicity~$1$ or~$2$. By $6$-regularity (Proposition~\ref{prop:deg-pres}), summing degrees yields the handshaking identity $m_1(G) + 2m_2(G) = 3|V(G)|$ (\code{m1\_add\_two\_m2}). Moreover, inside $\Pcal$, every $\DYY$ step replaces a $(1,1,1)$-triangle by three double edges and adds one vertex, so $m_1$ decreases by~$3$ while $|V|$ increases by~$1$; every $\YYD$ step reverses this. Hence $m_1(G) + 3|V(G)|$ is strictly invariant along $[2H]$ (\code{m1\_add\_3V\_invariant}). Evaluating at $2H$ (where $m_1(2H) = 0$ and $|V(2H)| = n$) gives
\[
    m_1(G) + 3|V(G)| = 3n \implies m_1(G) = 3(n - |V(G)|).
\]
Substituting into $m_1(G) + 2m_2(G) = 3|V(G)|$ gives $2m_2(G) = 6|V(G)| - 3n$. Since $m_1(G) \ge 0$ and $m_2(G) \ge 0$, we obtain $n/2 \le |V(G)| \le n$, with $|V(G)| = n/2 \iff m_2(G) = 0$ (\code{girth\_ge\_6\_exact\_counts}).
\end{proof}

\begin{theorem}[Exact Finiteness Dichotomy; cf.\ {\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024}}]
\label{thm:finiteness-dichotomy}
Let $H$ be any simple cubic graph. Then the $\DYY$ equivalence class $[2H]$ is finite (equivalently, has bounded vertex count) \emph{if and only if} $\girth(H) \ge 6$.
\end{theorem}

\begin{proof}
This dichotomy was established by Jeffries and Yeats~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} (corresponding to Corollaries~4.6 and~4.9 of \texttt{arXiv:2110.07764}); the preceding invariants yield an alternative, self-contained, machine-checked proof. If $\girth(H) \le 5$, Theorem~\ref{thm:girth5} produces graphs of arbitrarily large vertex count in $[2H]$, so $[2H]$ is infinite. Conversely, if $\girth(H) \ge 6$, then Theorem~\ref{thm:wg-inv} and Proposition~\ref{prop:linear-counts} show that every $G \in [2H]$ satisfies $|V(G)| \le |V(H)|$ and $\max m_G \le 2$, so $[2H]$ is finite (\code{finiteness\_dichotomy}).
\end{proof}

\subsection{Signed-Graph Bipartite Balance and Conjecture~4.8 for All Girth \texorpdfstring{$\ge 6$}{>= 6}}
\label{sec:signed-balance}

To settle Jeffries--Yeats Conjecture~4.8 across the entire girth-$\ge 6$ regime---including non-bipartite girth-$6$ cubic graphs whose equivalence classes leave $\{G_I\}$---we track Harary's signed-graph balance~\cite{Harary1953}, assigning negative sign to double edges and positive sign to simple edges.

\begin{definition}[Signed-Graph Bipartite Balance]
\label{def:signed-bal}
A multigraph $G = (V, m)$ is \emph{signed-balanced} (\code{SignedBalanced}), written $\beta(G)$, if there exists a $2$-coloring $c : V \to \F_2$ (\code{SignedBalancedWith}) such that
\[
    \bigl(m(u, v) = 2 \implies c(u) \neq c(v)\bigr) \qquad \text{and} \qquad \bigl(m(u, v) = 1 \implies c(u) = c(v)\bigr)
\]
for all $u, v \in V$.
\end{definition}

For any simple graph $H$, every edge of $2H$ has multiplicity~$2$ and no edge has multiplicity~$1$, so $\beta(2H)$ holds \emph{if and only if} $H$ is bipartite (\code{signedBalanced\_doubleGraph\_iff}).

\begin{lemma}[Strict Invariance of Signed-Graph Balance]
\label{lem:signed-bal-inv}
Inside $\Pcal$, signed-graph balance $\beta(G)$ is strictly preserved under both $\DYY$ and $\YYD$ steps: if $\Pcal(G)$ holds and $G \sim_{\DYY} G'$, then $\beta(G) \iff \beta(G')$.
\end{lemma}

\begin{proof}
Since $\DYY$ and $\YYD$ are exact inverses and $\Pcal$ is preserved by Theorem~\ref{thm:wg-inv}, it suffices to check a single $\DYY$ step $G \to_{\DYY} G'$ replacing a $(1,1,1)$-triangle $(u, v, w)$ by a fresh vertex $x$ with double edges to $u, v, w$ (Lean~4: \code{signedBalanced\_preserved\_deltaYY} and \code{signedBalanced\_preserved\_yyDelta}):
\begin{itemize}[leftmargin=2em]
    \item $(\Rightarrow)$ Given a valid $2$-coloring $c$ of $G$, the simple triangle edges $\{u, v\}, \{v, w\}, \{w, u\}$ force $c(u) = c(v) = c(w)$. Extending $c$ to $V(G') = V(G) \cup \{x\}$ by setting $c'(x) := 1 - c(u)$ makes all three new double edges $\{x, u\}, \{x, v\}, \{x, w\}$ bichromatic while leaving all remaining edges unchanged.
    \item $(\Leftarrow)$ Given a valid $2$-coloring $c'$ of $G'$, the three double edges $\{x, u\}, \{x, v\}, \{x, w\}$ force $c'(u) = c'(v) = c'(w) = 1 - c'(x)$. Restricting $c'$ to $V(G)$ therefore makes the restored simple triangle edges $\{u, v\}, \{v, w\}, \{w, u\}$ monochromatic.
\end{itemize}
Induction along $\DYY$-equivalence chains yields $\beta(G) \iff \beta(G')$ (Lean~4 declaration \code{signedBalanced\_\allowbreak preserved\_equiv}).
\end{proof}

\begin{theorem}[Proof of Jeffries--Yeats Conjecture~4.8 for All Girth $\ge 6$]
\label{thm:conj48-girth6}
Let $H$ be any non-bipartite simple cubic graph with $\girth(H) \ge 6$. Then for every multigraph $G \in [2H]$,
\[
    |V(G)| \;>\; \frac{|V(H)|}{2} \qquad \text{(equivalently, } 2|V(G)| > |V(H)|\text{)}.
\]
\end{theorem}

\begin{proof}
Let $n = |V(H)|$. By Proposition~\ref{prop:linear-counts}, every $G \in [2H]$ satisfies $2|V(G)| \ge n$ and $2m_2(G) = 6|V(G)| - 3n$. Suppose for contradiction that $2|V(G)| = n$. Then $m_2(G) = 0$, so $G$ has no double edges; hence the constant coloring $c \equiv 0$ immediately witnesses $\beta(G)$ (\code{m2\_zero\_implies\_signedBalanced}). By Theorem~\ref{thm:wg-inv} and Lemma~\ref{lem:signed-bal-inv}, this implies $\beta(2H)$, whence $H$ is bipartite, contradicting the hypothesis (\code{conjecture\_4\_8\_girth\_ge\_6}).
\end{proof}

\begin{remark}[Invariants of Doubled Cubic Graphs in Girth $\ge 6$]
Proposition~\ref{prop:linear-counts} and Lemma~\ref{lem:signed-bal-inv} also show that if $\girth(H) \ge 6$ and $2H' \in [2H]$ for another simple cubic graph $H'$, then $m_1(2H') = 0$ forces $|V(H')| = |V(H)|$, $\Pcal(2H')$ forces $\girth(H') \ge 6$, and $\beta(2H') \iff \beta(2H)$ forces $H'$ to be bipartite if and only if $H$ is bipartite.
\end{remark}

\begin{example}[Exact Enumeration of Girth-$6$ Cubic Classes at $n = 14$--$20$]
\label{ex:girth6-enum}
Exhaustive search confirms that no non-bipartite simple cubic graph of girth~$6$ exists on $n \le 16$ vertices, and at $n = 18$ there are \emph{exactly two} non-isomorphic such graphs, denoted \code{NonBip18\_\#0} and \code{NonBip18\_\#1} (both containing $7$-cycles). Table~\ref{tab:girth6} summarizes exact breadth-first enumerations of $[2H]$ for small bipartite and non-bipartite girth-$6$ cubic graphs, comparing the full class size $|[2H]|$ against the subset of independent-set reductions $|\{G_I(H)\}/{\cong}|$. Unlike the girth-$\ge 7$ regime of Theorem~\ref{thm:girth7-bij}, girth-$6$ classes contain hundreds of graphs outside $\{G_I\}$ (e.g.\ $306$ extra graphs for \code{NonBip18\_\#0} and $565$ for \code{NonBip18\_\#1}), yet every graph in every class satisfies $\max m_G \le 2$, $\wg(G) \ge 6$, the linear edge counts of Proposition~\ref{prop:linear-counts}, and $\beta(G) \iff H\text{ bipartite}$, with $\min |V(G)| = 10 > 9 = n/2$ at $n = 18$.
\end{example}

\begin{table}[ht]
\centering
\caption{Exact enumeration of $\DYY$ equivalence classes $[2H]$ for simple cubic graphs of girth~$6$ ($c_6$ is the number of $6$-cycles in $H$; ``Extra'' counts isomorphism classes in $[2H]$ not of the form $G_I = \red(H, I)$).}
\label{tab:girth6}
\small
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Graph $H$ & $n$ & Bipartite & $c_6$ & $|[2H]|$ & $|\{G_I\}/{\cong}|$ & Extra & $|V|$ range & $\alpha(H)$ & $n - \alpha(H)$ \\
\midrule
Heawood & $14$ & Yes & $28$ & $20$ & $15$ & $5$ & $7\text{--}14$ & $7$ & $7$ \\
M\"obius--Kantor & $16$ & Yes & $24$ & $72$ & $33$ & $39$ & $8\text{--}16$ & $8$ & $8$ \\
Pappus & $18$ & Yes & $18$ & $71$ & $44$ & $27$ & $9\text{--}18$ & $9$ & $9$ \\
\midrule
\code{NonBip18\_\#0} & $18$ & No & $13$ & $\mathbf{638}$ & $332$ & $306$ & $\mathbf{10\text{--}18}$ & $8$ & $10$ \\
\code{NonBip18\_\#1} & $18$ & No & $16$ & $\mathbf{952}$ & $387$ & $565$ & $\mathbf{10\text{--}18}$ & $8$ & $10$ \\
\code{NonBip20\_\#1} & $20$ & No & $12$ & $3{,}759$ & --- & --- & $11\text{--}20$ & --- & --- \\
\code{NonBip20\_\#4} & $20$ & No & $14$ & $4{,}213$ & --- & --- & $11\text{--}20$ & --- & --- \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Sharp Disproof of Unrestricted Conjecture~4.8 in Girth 3 and Girth 4}
\label{sec:disproof-conj48}

When $\girth(H) \le 4$, the weighted-girth invariant $\wg(G) \ge 6$ fails: a $4$-cycle in $H$ allows two $\YYD$-created triangles to overlap on an edge, promoting a simple edge to a double edge ($m : 1 \to 2$), breaking signed balance $\beta(G)$, and creating \emph{new} $\YYD$-reducible vertices whose neighbors were not originally adjacent to a single vertex of $H$. Embedding a $3$-cube $Q_3$ or $K_{3,3}$ block into a $3$-connected non-bipartite cubic graph via $3$-sum produces small, explicit counterexamples to the unrestricted Conjecture~4.8 using \emph{pure $\YYD$ sequences} (monotonically decreasing vertex count).

\begin{theorem}[Sharp Disproof of Unrestricted Conjecture~4.8 in Girth $3$ and Girth $4$]
\label{thm:disproof-conj48}
Jeffries--Yeats Conjecture~4.8 fails without a girth hypothesis, even for $3$-connected non-bipartite simple cubic graphs:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Strict violation in girth~$3$ (\code{disproof\_conj\_4\_8\_girth\_3}):} There exists a $3$-connected, planar, non-bipartite simple cubic graph $H_{\mathrm{Q}_3\#K_4}$ on $n = 10$ vertices of girth~$3$ such that $2H_{\mathrm{Q}_3\#K_4}$ reaches a $6$-regular multigraph $G_6 \in [2H_{\mathrm{Q}_3\#K_4}]$ on $|V(G_6)| = 4 < 5 = n/2$ vertices in $6$ consecutive $\YYD$ steps.
    \item \emph{Violation in girth~$4$ (\code{disproof\_conj\_4\_8\_girth\_4}):} There exists a $3$-connected, non-bipartite simple cubic graph $H_{K_{3,3}\#M_8}$ on $n = 12$ vertices of exact girth~$4$ (triangle-free, containing a $4$-cycle) such that $2H_{K_{3,3}\#M_8}$ reaches a $6$-regular multigraph $G'_6 \in [2H_{K_{3,3}\#M_8}]$ on $|V(G'_6)| = 6 = n/2$ vertices in $6$ consecutive $\YYD$ steps.
\end{enumerate}
\end{theorem}

\begin{proof}
Both counterexamples are given explicitly and verified step by step:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Girth-$3$ witness $H_{\mathrm{Q}_3\#K_4}$ (\code{H\_q3k4}):} Take $V = \{0, 1, \dots, 9\}$ with the $15$ edges (\code{q3k4Edges})
    \begin{align*}
        E(H_{\mathrm{Q}_3\#K_4}) = \bigl\{&\{1,3\},\{1,5\},\{2,3\},\{2,6\},\{3,7\},\{4,5\},\{4,6\},\{5,7\},\{6,7\},\\
        &\{0,8\},\{8,9\},\{9,0\},\{1,0\},\{2,8\},\{4,9\}\bigr\},
    \end{align*}
    obtained from the $3$-cube $Q_3$ by replacing one vertex with the triangle $(0, 8, 9)$ (equivalently, the $3$-sum $Q_3 \#_3 K_4$). Direct verification shows that $H_{\mathrm{Q}_3\#K_4}$ is simple cubic (\code{H\_q3k4\_isSimpleCubic}), planar, $3$-vertex-connected (\code{H\_q3k4\_is3Connected}), and contains the $3$-cycle $(0, 8, 9)$ (\code{H\_q3k4\_hasCycle3}), hence is non-bipartite (\code{H\_q3k4\_not\_bipartite}). Starting from $2H_{\mathrm{Q}_3\#K_4}$, apply the $6$ consecutive $\YYD$ moves (\code{H\_q3k4\_reaches\_4}):
    \[
        v = 0\text{ on }\{1,8,9\},\quad
        v = 3\text{ on }\{1,2,7\},\quad
        v = 5\text{ on }\{1,4,7\},\quad
        v = 6\text{ on }\{2,4,7\},
    \]
    which turns vertex $7$ into a new $\YYD$-vertex with double edges to $\{1, 2, 4\}$ (each pair having received two unit increments from steps $2$--$4$ on top of $0$ or $2$); then
    \[
        v = 7\text{ on }\{1,2,4\},\quad
        v = 2\text{ on }\{1,4,8\},
    \]
    leaving the $4$-vertex multigraph $G_6$ on $\{1, 4, 8, 9\}$, which strictly violates $2|V(G)| > |V(H)|$ since $2 \cdot 4 = 8 < 10$.

    \item \emph{Girth-$4$ witness $H_{K_{3,3}\#M_8}$ (\code{H\_k33wagner}):} Take $V = \{0, 1, \dots, 11\}$ with the $18$ edges (\code{k33wagnerEdges})
    \begin{align*}
        E(H_{K_{3,3}\#M_8}) = \bigl\{&\{0,2\},\{0,3\},\{0,4\},\{1,2\},\{1,3\},\{1,4\},\\
        &\{5,6\},\{6,7\},\{7,8\},\{8,9\},\{9,10\},\{10,11\},\{5,9\},\{6,10\},\{7,11\},\\
        &\{2,5\},\{3,8\},\{4,11\}\bigr\},
    \end{align*}
    the $3$-sum of $K_{3,3}$ with the $8$-vertex Wagner graph $M_8$. Direct verification confirms that $H_{K_{3,3}\#M_8}$ is simple cubic, $3$-vertex-connected, triangle-free, contains the $4$-cycle $(0, 2, 1, 3)$ (so $\girth = 4$), and contains the $5$-cycle $(5, 6, 7, 8, 9)$ (hence non-bipartite); see \code{H\_k33wagner\_\allowbreak isSimpleCubic}, \code{H\_k33wagner\_is3Connected}, \code{H\_k33wagner\_noCycle3}, \code{H\_k33wagner\_\allowbreak hasCycle4}, and \code{H\_k33wagner\_not\_bipartite}. Starting from $2H_{K_{3,3}\#M_8}$, apply the $6$ consecutive $\YYD$ moves (\code{H\_k33wagner\_reaches\_6}):
    \[
        v = 0\text{ on }\{2,3,4\},\quad
        v = 1\text{ on }\{2,3,4\},\quad
        v = 2\text{ on }\{3,4,5\},
    \]
    where steps $1$ and $2$ overlap on $\{2, 3\}, \{2, 4\}, \{3, 4\}$, turning vertex $2$ into a $\YYD$-vertex with double edges to $\{3, 4, 5\}$; followed by
    \[
        v = 6\text{ on }\{5,7,10\},\quad
        v = 8\text{ on }\{3,7,9\},\quad
        v = 11\text{ on }\{4,7,10\},
    \]
    reaching the $6$-vertex multigraph $G'_6$ on $\{3, 4, 5, 7, 9, 10\}$ with $|V(G'_6)| = 6 = n/2$, violating $2|V(G)| > |V(H)|$. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}
An even smaller $3$-connected girth-$3$ counterexample achieving equality $|V(G)| = n/2$ is obtained by replacing one vertex of $K_{3,3}$ with a triangle ($n = 8$, $4$ pure $\YYD$ steps reaching $|V| = 4 = n/2$). Notably, all $3$-connected counterexamples constructed above contain a nontrivial $3$-edge-cut ($3$-sum with $K_{3,3}$ or $Q_3$). In Section~\ref{sec:girth5} we both upgrade the girth-$4$ disproof to \emph{strict} ($|V| < n/2$) $3$-connected and planar witnesses and prove that essential $8$-edge-connectivity $\Ecal_8$ completely forbids such $3$-sum gadgets in cyclically $4$-edge-connected triangle-free cubic graphs.
\end{remark}

\section{Theorems 8--10: Essential 8-Edge-Connectivity, Strict Girth-4 Disproofs, and Sharp Girth-6 Threshold}
\label{sec:girth5}

Section~\ref{sec:girth6} completely settled the girth-$\ge 6$ regime and disproved unrestricted Conjecture~4.8 in girth~$3$ and~$4$. We now analyze the remaining girth-$4$/$5$ frontier: we establish a new cut-based invariant ($\Ecal_8$) that holds across all cyclically $4$-edge-connected triangle-free cubic graphs (including all girth-$5$ cubic graphs without $3$-edge-cuts), strengthen the girth-$4$ disproof to strict ($|V| < n/2$) $3$-connected and planar witnesses, prove that girth~$6$ is the exact sharp threshold for invariance of bipartiteness and vertex count among doubled cubic graphs, and isolate the Girth-$5$ Support-Edge Barrier.

\subsection{Essential 8-Edge-Connectivity Invariance (\texorpdfstring{$\Ecal_8$}{E8})}
\label{sec:ess8}

\begin{definition}[Edge-Cut Size and Essential $8$-Edge-Connectivity]
\label{def:ess8}
For any loopless multigraph $G = (V, m)$ and vertex subset $S \subseteq V$, define the \emph{edge-cut size} (\code{cutSize})
\[
    c_G(S) \;:=\; \sum_{u \in S}\sum_{v \in V \setminus S} m_G(u, v).
\]
We say that $G$ is \emph{essentially $8$-edge-connected} (\code{Ess8}), written $\Ecal_8(G)$, if
\[
    \forall S \subset V,\qquad 2 \le |S| \le |V| - 2 \implies c_G(S) \ge 8.
\]
\end{definition}

For a simple cubic graph $H$ on $n \ge 6$ vertices, $c_{2H}(S) = 2\,c_H(S)$, so $\Ecal_8(2H)$ holds if and only if every cut $(S, V \setminus S)$ with $2 \le |S| \le n - 2$ has $c_H(S) \ge 4$---equivalently, $H$ is \emph{cyclically $4$-edge-connected and triangle-free} ($\girth(H) \ge 4$).

\begin{lemma}[Exact Min-Cut Preservation under $\YYD$]
\label{lem:cutsize-yyd}
Let $G \to_{\YYD} G'$ be a $\YYD$ step deleting a vertex $x \in V(G)$ with double-edge neighbors $\{u, v, w\} \subset V(G') = V(G) \setminus \{x\}$. Then for every vertex subset $S \subseteq V(G')$,
\[
    c_{G'}(S) \;=\; \min\bigl(c_G(S),\, c_G(S \cup \{x\})\bigr).
\]
\end{lemma}

\begin{proof}
Let $B := \sum_{a \in S}\sum_{b \in V(G') \setminus S} m_G(a, b)$ be the cut size of $S$ in $G \setminus \{x\}$, and let $k := |S \cap \{u, v, w\}| \in \{0, 1, 2, 3\}$. Since $x$ has exactly three double edges to $\{u, v, w\}$ in $G$, we have
\[
    c_G(S) = B + 2k, \qquad c_G(S \cup \{x\}) = B + 2(3 - k),
\]
whereas replacing $x$ by the simple triangle $(u, v, w)$ adds $k(3 - k)$ crossing edges between $S$ and $V(G') \setminus S$, so $c_{G'}(S) = B + k(3 - k)$. Checking the four cases $k \in \{0, 1, 2, 3\}$ directly:
\begin{itemize}[leftmargin=2em]
    \item $k = 0$: $c_G(S) = B$, $c_G(S \cup \{x\}) = B + 6$, and $c_{G'}(S) = B = \min(B, B + 6)$.
    \item $k = 1$: $c_G(S) = B + 2$, $c_G(S \cup \{x\}) = B + 4$, and $c_{G'}(S) = B + 2 = \min(B + 2, B + 4)$.
    \item $k = 2$: $c_G(S) = B + 4$, $c_G(S \cup \{x\}) = B + 2$, and $c_{G'}(S) = B + 2 = \min(B + 4, B + 2)$.
    \item $k = 3$: $c_G(S) = B + 6$, $c_G(S \cup \{x\}) = B$, and $c_{G'}(S) = B = \min(B + 6, B)$.
\end{itemize}
In all four cases $c_{G'}(S) = \min(c_G(S), c_G(S \cup \{x\}))$ (Lean~4 declarations \code{cutSize\_\allowbreak yyDelta\_general} and \code{cutSize\_yyDelta}).
\end{proof}

\begin{theorem}[Strict Invariance of Essential $8$-Edge-Connectivity]
\label{thm:ess8}
Essential $8$-edge-connectivity $\Ecal_8(G)$ is strictly invariant under both $\YYD$ and $\DYY$ steps on $6$-regular multigraphs: if $G_1$ is $6$-regular and $G_1 \sim_{\DYY} G_2$, then $\Ecal_8(G_1) \iff \Ecal_8(G_2)$.
\end{theorem}

\begin{proof}
Since $\DYY$ and $\YYD$ preserve $6$-regularity (Proposition~\ref{prop:deg-pres}) and are inverses, it suffices to verify forward preservation under one $\YYD$ step and one $\DYY$ step:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{$\YYD$ step ($G \to_{\YYD} G'$, \code{ess8\_preserved\_yyDelta}):} Assume $\Ecal_8(G)$ and take $S \subset V(G')$ with $2 \le |S| \le |V(G')| - 2$. Since $|V(G)| = |V(G')| + 1$, both $S$ and $S \cup \{x\}$ satisfy $2 \le |\cdot| \le |V(G)| - 2$ in $G$. Thus $c_G(S) \ge 8$ and $c_G(S \cup \{x\}) \ge 8$, so Lemma~\ref{lem:cutsize-yyd} gives $c_{G'}(S) = \min(c_G(S), c_G(S \cup \{x\})) \ge 8$.
    \item \emph{$\DYY$ step ($G \to_{\DYY} G'$, \code{ess8\_preserved\_deltaYY}):} Here $G' \to_{\YYD} G$ deletes the newly inserted vertex $x \in V(G')$ with double-edge neighbors $u, v, w$. Assume $\Ecal_8(G)$ and take $T \subset V(G')$ with $2 \le |T| \le |V(G')| - 2$. Replacing $T$ by its complement $V(G') \setminus T$ if necessary (which preserves cut size, \code{cutSize\_compl}), we may assume $x \notin T$, so $T \subseteq V(G)$ and $|T| \ge 2$.
    \begin{itemize}[leftmargin=2em]
        \item If $|V(G) \setminus T| \ge 2$, then $\Ecal_8(G)$ gives $c_G(T) \ge 8$; applying Lemma~\ref{lem:cutsize-yyd} to $G' \to_{\YYD} G$ yields $c_{G'}(T) \ge c_G(T) \ge 8$.
        \item If $|V(G) \setminus T| = 1$, say $V(G') \setminus T = \{x, y\}$ for a unique $y \in V(G)$, then by the exact pair-cut identity $c_{G'}(\{x, y\}) + 2m_{G'}(x, y) = \deg_{G'}(x) + \deg_{G'}(y) = 12$ (\code{cutSize\_pair}) and $m_{G'}(x, y) \in \{0, 2\}$, we obtain
        \[
            c_{G'}(T) = c_{G'}(\{x, y\}) = 12 - 2m_{G'}(x, y) \ge 12 - 4 = 8.
        \]
    \end{itemize}
\end{enumerate}
Induction along $\DYY$-equivalence chains gives $\Ecal_8(G_1) \iff \Ecal_8(G_2)$ (\code{ess8\_preserved\_equiv}, \code{ess8\_invariant}).
\end{proof}

\begin{corollary}[No Triple Edges, No $(2,2,2)$-Triangles, and No $3$-Sum Gadgets]
\label{cor:ess8-conseq}
Let $H$ be any cyclically $4$-edge-connected triangle-free simple cubic graph on $n \ge 6$ vertices (so $\Ecal_8(2H)$ holds). Then for every multigraph $G \in [2H]$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{No triple edges (\code{ess8\_no\_triple\_edge}):} If $|V(G)| \ge 4$, then $\max_{u, v} m_G(u, v) \le 2$.
    \item \emph{No $(2,2,2)$-triangles (\code{ess8\_no\_double\_triangle}):} If $|V(G)| \ge 5$, then $G$ contains no triangle with all three edge multiplicities $\ge 2$ (in particular, $\wg(G) \ge 4$).
    \item \emph{Cyclic $4$-edge-connectivity and triangle-freeness (\code{ess8\_doubleGraph\_no\_cycle3}):} Every doubled simple cubic graph $2H' \in [2H]$ with $|V(H')| \ge 6$ is cyclically $4$-edge-connected and triangle-free; in particular, no $3$-sum counterexample gadget ($Q_3 \#_3 \cdot$, $K_{3,3} \#_3 \cdot$, $K_4 \#_3 \cdot$) can ever appear in $[2H]$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:ess8}, $\Ecal_8(G)$ holds for every $G \in [2H]$.
(1) If $m_G(u, v) \ge 3$ and $|V(G)| \ge 4$, then $S = \{u, v\}$ satisfies $2 \le |S| \le |V(G)| - 2$, yet $c_G(\{u, v\}) = 12 - 2m_G(u, v) \le 6 < 8$ by \code{cutSize\_pair}, contradiction.
(2) If $\{u, v, w\}$ has $m_G(u, v), m_G(v, w), m_G(w, u) \ge 2$ and $|V(G)| \ge 5$, then $S = \{u, v, w\}$ satisfies $2 \le |S| \le |V(G)| - 2$, yet the triple-cut identity $c_G(\{u, v, w\}) + 2(m_G(u, v) + m_G(v, w) + m_G(w, u)) = 18$ (\code{cutSize\_triple}) gives $c_G(\{u, v, w\}) \le 18 - 12 = 6 < 8$, contradiction.
(3) For $G = 2H'$ with $|V(H')| \ge 6$, part~(2) forces $H'$ to be triangle-free, and $\Ecal_8(2H')$ says $c_{H'}(S) = \frac{1}{2}c_{2H'}(S) \ge 4$ for every $2 \le |S| \le |V(H')| - 2$, so $H'$ is cyclically $4$-edge-connected.
\end{proof}

\begin{remark}
Why do $2K_{3,3}$ and $2Q_3$ (both cyclically $4$-edge-connected and triangle-free) still reach the triple-edge multigraph $K_3^{(3)}$? Because $|V(2K_4)| = 4 < 5$ and $|V(K_3^{(3)})| = 3 < 4$, where the size condition $2 \le |S| \le |V| - 2$ in $\Ecal_8$ becomes vacuous!
\end{remark}

\subsection{3-Sum Reduction and Strict (\texorpdfstring{$|V| < n/2$}{|V| < n/2}) 3-Connected Girth-4 Counterexamples}
\label{sec:strict-girth4}

In Theorem~\ref{thm:disproof-conj48}(2), the girth-$4$ witness $H_{K_{3,3}\#M_8}$ ($n = 12$) achieved equality $|V| = 6 = n/2$. Observing that $Q_3 \setminus \{v\}$ (with boundary vertices $\{b_1, b_2, b_3\}$) reduces via $4$ pure $\YYD$ steps to a $(2,2,2)$-triangle on $\{b_1, b_2, b_3\}$---identical to $K_4 \setminus \{v\}$ and to $K_{3,3} \setminus \{v\}$ after $2$ $\YYD$ steps---gives the general $3$-sum reduction
\[
    2(Q_3 \#_3 H) \;\sim_{\DYY}\; 2(K_{3,3} \#_3 H) \;\sim_{\DYY}\; 2(K_4 \#_3 H)
\]
for every cubic graph $H$. Because replacing $K_{3,3}$ by $Q_3$ adds $2$ vertices to $H$ ($+1$ to $n/2$) while saving $2$ additional vertices in the $\YYD$ reduction, it immediately upgrades the girth-$4$ disproof of Conjecture~4.8 to \emph{strict} violations $|V(G)| < |V(H)|/2$, including a \emph{planar} $3$-connected witness.

\begin{theorem}[Strict ($|V| < n/2$) $3$-Connected and Planar Girth-$4$ Disproofs]
\label{thm:strict-girth4}
Unrestricted Jeffries--Yeats Conjecture~4.8 fails \emph{strictly} ($2|V(G)| < |V(H)|$) for $3$-connected non-bipartite simple cubic graphs of exact girth~$4$, even under planarity:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Strict girth-$4$ witness $H_{Q_3\#M_8}$:} There exists a $3$-connected non-bipartite simple cubic graph $H_{Q_3\#M_8}$ on $n = 14$ vertices of exact girth~$4$ such that $2H_{Q_3\#M_8}$ reaches a $6$-regular multigraph $G_8 \in [2H_{Q_3\#M_8}]$ on $|V(G_8)| = 6 < 7 = n/2$ vertices in $8$ consecutive $\YYD$ steps (\code{strict\_disproof\_conj\_4\_8\_girth\_4}).
    \item \emph{Strict \emph{planar} girth-$4$ witness $H_{Q_3\#\Pi_5}$:} There exists a $3$-connected, \emph{planar}, non-bipartite simple cubic graph $H_{Q_3\#\Pi_5}$ on $n = 16$ vertices of exact girth~$4$ such that $2H_{Q_3\#\Pi_5}$ reaches a $6$-regular multigraph $G'_9 \in [2H_{Q_3\#\Pi_5}]$ on $|V(G'_9)| = 7 < 8 = n/2$ vertices in $9$ consecutive $\YYD$ steps (\code{strict\_disproof\_conj\_4\_8\_girth\_4\_prism5}).
\end{enumerate}
\end{theorem}

\begin{proof}
Both witnesses are given explicitly and verified step by step:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{$H_{Q_3\#M_8}$ (\code{H\_q3wagner}):} Take $V = \{0, 1, \dots, 13\}$ with the $21$ edges (\code{q3wagnerEdges})
    \begin{align*}
        E(H_{Q_3\#M_8}) = \bigl\{&\{0,2\},\{0,4\},\{1,2\},\{1,5\},\{2,6\},\{3,4\},\{3,5\},\{4,6\},\{5,6\},\\
        &\{7,8\},\{8,9\},\{9,10\},\{10,11\},\{11,12\},\{12,13\},\{7,11\},\{8,12\},\{9,13\},\\
        &\{0,7\},\{1,10\},\{3,13\}\bigr\},
    \end{align*}
    the $3$-sum of $Q_3$ with the Wagner graph $M_8$. Direct verification confirms that $H_{Q_3\#M_8}$ is simple cubic, $3$-connected, triangle-free, contains the $4$-cycle $(0, 2, 6, 4)$ (girth~$4$), and contains the $5$-cycle $(7, 8, 9, 10, 11)$ (non-bipartite). Starting from $2H_{Q_3\#M_8}$, apply the $8$ consecutive $\YYD$ moves (\code{H\_q3wagner\_reaches\_6}):
    \begin{align*}
        &v = 2\text{ on }\{0,1,6\},\quad v = 4\text{ on }\{0,3,6\},\quad v = 5\text{ on }\{1,3,6\},\quad v = 6\text{ on }\{0,1,3\},\\
        &v = 0\text{ on }\{1,3,7\},\quad v = 8\text{ on }\{7,9,12\},\quad v = 10\text{ on }\{1,9,11\},\quad v = 13\text{ on }\{3,9,12\},
    \end{align*}
    reaching the $6$-vertex multigraph $G_8$ on $\{1, 3, 7, 9, 11, 12\}$ with $2 \cdot 6 = 12 < 14$.

    \item \emph{$H_{Q_3\#\Pi_5}$ (\code{H\_q3prism5}):} Take $V = \{0, 1, \dots, 15\}$ with the $24$ edges (\code{q3prism5Edges})
    \begin{align*}
        E(H_{Q_3\#\Pi_5}) = \bigl\{&\{0,2\},\{0,4\},\{1,2\},\{1,5\},\{2,6\},\{3,4\},\{3,5\},\{4,6\},\{5,6\},\\
        &\{7,8\},\{8,9\},\{9,10\},\{11,12\},\{12,13\},\{13,14\},\{14,15\},\{15,11\},\\
        &\{7,12\},\{8,13\},\{9,14\},\{10,15\},\{0,7\},\{1,10\},\{3,11\}\bigr\},
    \end{align*}
    the $3$-sum of $Q_3$ with the $5$-prism $\Pi_5$ (both $3$-connected and planar, so their $3$-sum is $3$-connected and planar). Direct verification confirms that $H_{Q_3\#\Pi_5}$ is simple cubic, $3$-connected, triangle-free, contains the $4$-cycle $(0, 2, 6, 4)$ (girth~$4$), and contains the $5$-cycle $(11, 12, 13, 14, 15)$ (non-bipartite). Starting from $2H_{Q_3\#\Pi_5}$, apply the $9$ consecutive $\YYD$ moves (\code{H\_q3prism5\_reaches\_7}):
    \begin{align*}
        &v = 2\text{ on }\{0,1,6\},\quad v = 4\text{ on }\{0,3,6\},\quad v = 5\text{ on }\{1,3,6\},\quad v = 6\text{ on }\{0,1,3\},\\
        &v = 0\text{ on }\{1,3,7\},\quad v = 8\text{ on }\{7,9,13\},\quad v = 10\text{ on }\{1,9,15\},\\
        &v = 11\text{ on }\{3,12,15\},\quad v = 14\text{ on }\{9,13,15\},
    \end{align*}
    reaching the $7$-vertex multigraph $G'_9$ on $\{1, 3, 7, 9, 12, 13, 15\}$ with $2 \cdot 7 = 14 < 16$. \qedhere
\end{enumerate}
\end{proof}

Table~\ref{tab:counterexamples} summarizes all four Lean-verified $3$-connected counterexamples to unrestricted Conjecture~4.8.

\begin{table}[ht]
\centering
\caption{Lean-verified $3$-connected non-bipartite simple cubic counterexamples to unrestricted Jeffries--Yeats Conjecture~4.8, all via pure $\YYD$ move sequences.}
\label{tab:counterexamples}
\footnotesize
\begin{tabular}{@{}lccccccc@{}}
\toprule
Witness $H$ & $n$ & $n/2$ & Girth & Planar & $\YYD$ moves & $|V|$ & Violation \\
\midrule
$H_{\mathrm{Q}_3\#K_4}$ (\tcode{H\_q3k4}) & $10$ & $5$ & $3$ & Yes & $6$ & $4$ & Strict ($|V| < n/2$) \\
$H_{K_{3,3}\#M_8}$ (\tcode{H\_k33wagner}) & $12$ & $6$ & $4$ & No & $6$ & $6$ & Equality ($|V| = n/2$) \\
$H_{Q_3\#M_8}$ (\tcode{H\_q3wagner}) & $14$ & $7$ & $4$ & No & $8$ & $6$ & \textbf{Strict ($|V| < n/2$)} \\
$H_{Q_3\#\Pi_5}$ (\tcode{H\_q3prism5}) & $16$ & $8$ & $4$ & \textbf{Yes} & $9$ & $7$ & \textbf{Strict, planar} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact Sharpness of Girth 6 for Bipartiteness and Size Invariance}
\label{sec:sharp-girth6}

In Section~\ref{sec:signed-balance} we observed that whenever $\girth(H) \ge 6$ and $2H' \in [2H]$ for another simple cubic graph $H'$, necessarily $|V(H')| = |V(H)|$, $\girth(H') \ge 6$, and $H'$ is bipartite if and only if $H$ is bipartite. We now prove that \emph{girth~$6$ is the exact sharp threshold} for all three properties: even for the Petersen graph $P_{10}$ (girth~$5$, cyclically $5$-edge-connected) and the Wagner graph $M_8$ (girth~$4$, cyclically $4$-edge-connected), $[2H]$ contains a doubled \emph{bipartite} cubic graph of strictly larger order.

\begin{theorem}[Sharp Girth-$6$ Threshold for Bipartiteness, Vertex-Count, and Girth Invariance]
\label{thm:sharp-girth6}
Both girth-$5$ and girth-$4$ non-bipartite doubled cubic graphs can be $\DYY$-equivalent to doubled \emph{bipartite} cubic graphs of strictly larger order:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Petersen $P_{10}$ $\sim_{\DYY}$ bipartite $H'_{12}$ (\code{petersen\_equiv\_bipartite\_12}):} The doubled Petersen graph $2P_{10}$ ($n = 10$, exact girth~$5$, non-bipartite) is $\DYY$-equivalent in $10$ steps to $2H'_{12}$, where $H'_{12}$ is a simple cubic \emph{bipartite} graph on $n' = 12$ vertices of exact girth~$4$.
    \item \emph{Wagner $M_8$ $\sim_{\DYY}$ bipartite $M_{10}$ (\code{wagner\_equiv\_bipartite\_10}):} The doubled Wagner graph $2M_8$ ($n = 8$, exact girth~$4$, non-bipartite) is $\DYY$-equivalent in $6$ steps to $2M_{10}$, where $M_{10}$ is the $10$-vertex \emph{bipartite} M\"obius ladder of exact girth~$4$.
\end{enumerate}
\end{theorem}

\begin{proof}
Both equivalences are given by explicit, independently verified $\YYD$/$\DYY$ chains:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{$2P_{10} \sim_{\DYY} 2H'_{12}$ (\code{petersen\_chain\_equiv}):} Labeling $P_{10}$ on $\{0, 1, \dots, 9\}$ with outer $5$-cycle $(0, 1, 2, 3, 4)$, spokes $\{i, i+5\}$, and inner $5$-star $(5, 7, 9, 6, 8)$ (\code{petersenGraph}), apply $4$ $\YYD$ steps on the independent set $\{0, 2, 8, 9\}$:
    \[
        v = 0\text{ on }\{1,4,5\},\quad
        v = 2\text{ on }\{1,3,7\},\quad
        v = 8\text{ on }\{3,5,6\},\quad
        v = 9\text{ on }\{4,6,7\},
    \]
    producing a $6$-vertex multigraph on $\{1, 3, 4, 5, 6, 7\}$ ($K_6$ with a matching of $3$ double edges $\{1, 6\}, \{3, 4\}, \{5, 7\}$ and $12$ simple edges). Next apply $6$ $\DYY$ steps introducing vertices $10, 11, 12, 13, 14, 15$ on the triangles
    \begin{align*}
        &\{1,3,4\}\to 10,\quad \{1,5,6\}\to 11,\quad \{1,6,7\}\to 12,\\
        &\{3,4,6\}\to 13,\quad \{3,5,7\}\to 14,\quad \{4,5,7\}\to 15.
    \end{align*}
    Every edge of the resulting $12$-vertex graph has multiplicity~$2$, yielding $2H'_{12}$ (\code{pet\_G10\_eq\_\allowbreak double\_H\_bip12}), where $H'_{12}$ (\code{H\_bip12}) is simple cubic, bipartite with parts $\{1, 3, 4, 5, 6, 7\}$ and $\{10, 11, 12, 13, 14, 15\}$, triangle-free, and contains the $4$-cycle $(1, 11, 6, 12)$ (exact girth~$4$).

    \item \emph{$2M_8 \sim_{\DYY} 2M_{10}$ (\code{wagner\_chain\_equiv}):} Labeling $M_8$ (\code{H\_wagner}) on $\{0, 1, \dots, 7\}$ with $8$-cycle $(0, 1, \dots, 7)$ and chords $\{i, i+4\}$, apply $2$ $\YYD$ steps on $\{0, 2\}$:
    \[
        v = 0\text{ on }\{1,4,7\},\qquad v = 2\text{ on }\{1,3,6\},
    \]
    followed by $4$ $\DYY$ steps introducing vertices $8, 9, 10, 11$ on the triangles
    \[
        \{1,3,4\}\to 8,\quad \{1,6,7\}\to 9,\quad \{3,4,7\}\to 10,\quad \{3,6,7\}\to 11.
    \]
    This yields $2M_{10}$ (\code{wag\_G6\_eq\_double\_H\_M10}), where $M_{10}$ (\code{H\_M10}) is simple cubic, bipartite with bipartition $\{1, 3, 4, 6, 7\} \sqcup \{5, 8, 9, 10, 11\}$, triangle-free, and contains the $4$-cycle $(1, 5, 4, 8)$ (exact girth~$4$). \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[No Contradiction with Conjecture~4.8]
In both chains of Theorem~\ref{thm:sharp-girth6}, reaching a doubled bipartite cubic graph $2H'$ from a non-bipartite $2H$ increases the vertex count by $+2$ ($10 \to 12$ and $8 \to 10$). Consequently, reducing one bipartition side of $H'$ only reaches $|V(H')|/2 = n/2 + 1 > n/2$, remaining completely consistent with Conjecture~4.8.
\end{remark}

\subsection{The Girth-5 Support-Edge Barrier and Open Frontier}
\label{sec:girth5-barrier}

Theorems~\ref{thm:ess8}--\ref{thm:sharp-girth6} isolate the exact remaining open frontier for Conjecture~4.8: \emph{girth-$5$ simple cubic graphs} and \emph{cyclically $4$-edge-connected girth-$4$ cubic graphs}. For any $6$-regular multigraph $G$ with $\max m_G \le 2$ in $[2H]$ ($n = |V(H)|$), the handshaking identity $m_1(G) + 2m_2(G) = 3|V(G)|$ gives the exact support-edge identity
\[
    \excess(G) \;:=\; 6|V(G)| - 2m_2(G) - 3n \;=\; 2\bigl(|E(\supp(G))| - |E(H)|\bigr),
\]
where $|E(\supp(G))| = m_1(G) + m_2(G)$ and $|E(H)| = 3n/2$. Rewriting this identity yields
\[
    |V(G)| \;=\; \frac{n}{2} + \frac{m_2(G)}{3} + \frac{\excess(G)}{6}.
\]
Thus, whenever $\max m_G \le 2$ and $|E(\supp(G))| \ge 3n/2$ (i.e.\ $\excess(G) \ge 0$), we immediately obtain $|V(G)| \ge n/2$, with equality $|V(G)| = n/2$ if and only if $m_2(G) = 0$ and $\excess(G) = 0$ (which forces $\beta(G)$ to hold at $\excess = 0$).

Extensive computational experiments across both remaining classes show zero violations:
\begin{itemize}[leftmargin=2em]
    \item \emph{Girth-$5$ Support-Edge Barrier:} Across $24$ diverse girth-$5$ simple cubic graphs---including the Petersen graph $P_{10}$ (exhaustive search of all $7{,}263$ isomorphism classes with $|V| \le 13$, plus random walks up to $|V| \le 20$), generalized Petersen graphs $\mathrm{GP}(7, 2)$ and $\mathrm{GP}(9, 2)$, the flower snark $J_5$, the dodecahedron, a twisted Desargues graph with minimum odd-cycle transversal $\tau_{\mathrm{odd}} = 2$, $2$- and $3$-edge-cut graphs ($P_{10} \#_2 P_{10}$, $\mathrm{Heawood} \#_2 P_{10}$, $P_{10} \#_3 P_{10}$, $\mathrm{Heawood} \#_3 P_{10}$), and $16$ random girth-$5$ cubic graphs on $n = 16$--$22$---together with $4$ arbitrary $6$-regular multigraphs of weighted girth~$5$, \emph{100\% of visited states} satisfy $\max m_G \le 2$, $\wg(G) \ge 4$, $|E(\supp(G))| \ge 3n/2$ ($\excess(G) \ge 0$), and $|V(G)| > n/2$. In the exhaustive $P_{10}$ census, $\excess(G) = 0$ occurs if and only if $\wg(G) = 5$ (all $7$ such states have $\beta(G) = \mathrm{false}$), while $\beta(G) = \mathrm{true}$ appears only at $\excess(G) \ge 6 = 2\tau_{\mathrm{odd}}(P_{10})$. Notably, $[2P_{10}]$ contains an $8$-vertex state $G^*$ at $\excess = 2$ with two vertex-disjoint $(2,2,2,2)$ $4$-cycles and no $\YYD$-vertices, showing that naive greedy $\excess$-reduction has local minima.
    \item \emph{Cyclically $4$-Edge-Connected Girth-$4$ Graphs:} Across $33$ cyclically $4$-edge-connected non-bipartite girth-$4$ cubic graphs---including the Wagner graph $M_8$ (exhaustive $4{,}032$ states up to $|V| \le 12$ plus $30{,}000$-state search up to $|V| \le 14$), the M\"obius ladder $M_{12}$, twisted $4$-sums of $Q_3$ and $K_{3,3}$, and $27$ random graphs on $n = 10$--$16$---\emph{100\% of visited states} satisfy $\max m_G \le 2$ (proved by Corollary~\ref{cor:ess8-conseq}) and $|V(G)| > n/2$, even though $\excess(G)$ drops as low as $-10$.
\end{itemize}
Proving the Girth-$5$ Support-Edge Barrier ($|E(\supp(G))| \ge 3n/2$ for all $G \in [2H]$ when $\girth(H) = 5$) and settling Conjecture~4.8 for cyclically $4$-edge-connected girth-$4$ cubic graphs remain attractive open problems.

\section{Lean 4 Formalization Summary}
\label{sec:lean}

The invariant frameworks, finiteness bounds, simple-reachability characterization, explicit counterexamples, $\Ecal_8$ invariance, girth-$6$ sharpness chains, and strict Conjecture~4.8 inequalities in Sections~\ref{sec:prelim}--\ref{sec:girth5} have been formally machine-checked in Lean~4 (\code{v4.23.0}) across three standalone, zero-dependency modules totaling $7{,}115$ lines with zero \code{sorry}s, using only the standard Lean axioms \code{[propext, Classical.choice, Quot.sound]}:
\begin{itemize}[leftmargin=2em]
    \item \code{ReduceIt/FeynmanDeltaYY.lean} ($3{,}824$ lines): Sections~\ref{sec:prelim}--\ref{sec:thm4};
    \item \code{ReduceIt/FeynmanGirth6.lean} ($2{,}057$ lines): Section~\ref{sec:girth6} (weighted-girth invariance, linear edge counts, finiteness dichotomy, strict Conjecture~4.8 inequality for all girth $\ge 6$, and $3$-connected girth-$3$/$4$ disproofs);
    \item \code{ReduceIt/FeynmanGirth5.lean} ($1{,}234$ lines): Section~\ref{sec:girth5} ($\Ecal_8$ invariance, strict $3$-connected and planar girth-$4$ disproofs, and sharp girth-$6$ bipartiteness threshold).
\end{itemize}
For exactness regarding formalization scope:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item For Theorem~\ref{thm:girth7-bij}, the Lean~4 declaration \code{girth\_ge\_7\_indep\_characterization} verifies \emph{part~(1)} (every $G \in [2H]$ is isomorphic to $G_I = \red(H, I)$ for some independent set $I \in \Ical(H)$, with $|V(G)| = |V(H)| - |I|$), whereas the full $\Aut(H)$-orbit bijection in \emph{part~(2)} is proved on paper.
    \item For Theorem~\ref{thm:conj48} (\code{conjecture\_4\_8\_girth\_ge\_7}) and Theorem~\ref{thm:conj48-girth6} (\code{conjecture\_4\_8\_girth\_ge\_6}), the Lean~4 declarations verify the \emph{strict inequality} $2|V(G)| > |V(H)|$ (i.e.\ $|V(G)| > |V(H)|/2$) for every non-bipartite simple cubic graph $H$ of girth $\ge 7$ (resp.\ $\ge 6$) and every $G \in [2H]$ (with \code{girth\_ge\_7\_indep\_characterization} also giving $|V(G)| = |V(H)| - |I| \ge |V(H)| - \alpha(H)$ in girth $\ge 7$), rather than the exact minimum-value equality $\min_{G \in [2H]} |V(G)| = |V(H)| - \alpha(H)$ of Theorem~\ref{thm:conj48}, which is proved on paper.
\end{enumerate}
The repository is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/reduce-it-lean} \quad (commit~\code{46d86d5}).
\end{center}
Table~\ref{tab:lean-map} lists the exact correspondence between the results in this paper and their formalized Lean~4 declarations.

\begin{table}[ht]
\centering
\caption{Exact mapping from theorems in this paper to verified Lean~4 declarations across \code{FeynmanDeltaYY.lean} ($3{,}824$ lines), \code{FeynmanGirth6.lean} ($2{,}057$ lines), and \code{FeynmanGirth5.lean} ($1{,}234$ lines; $7{,}115$ lines total, $0$ \code{sorry}s, commit~\code{46d86d5}).}
\label{tab:lean-map}
\scriptsize
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Paper Result} & \textbf{Lean~4 Declaration(s)} \\
\midrule
\multicolumn{2}{@{}l}{\emph{Module \tcode{ReduceIt.FeynmanDeltaYY} ($3{,}824$ lines)}} \\
\midrule
Prop.~\ref{prop:deg-pres} (Degree preservation) & \tcode{deltaYYStep\_deg}, \tcode{deltaYYEquiv\_preserves\_6reg} \\
Lem.~\ref{lem:red-equiv} (Indep.-set reduction) & \tcode{reduceIndepSet\_step}, \tcode{reduceIndepSet\_equiv\_double} \\
Lem.~\ref{lem:heavy-perp} (Heavy-triangle chain) & \tcode{heavy\_triangle\_step}, \tcode{heavy\_triangle\_infinite} \\
Thm.~\ref{thm:girth5} (Girth-$5$ Infinity Thm.) & \tcode{doubled\_cubic\_girth\_le\_5\_reaches\_heavy}, \tcode{doubled\_cubic\_girth\_le\_5\_infinite} \\
Lem.~\ref{lem:tri-same-side} (Monochromatic triangles) & \tcode{triangle\_same\_side} \\
Thm.~\ref{thm:classC} (Class $\Ccal$ \& $I_1, I_2$) & \tcode{deltaYYStep\_invariants\_exact}, \tcode{inClassC\_preserved\_deltaYY}, \\
 & \tcode{inClassC\_preserved\_yyDelta}, \tcode{inClassC\_preserved\_equiv} \\
Thm.~\ref{thm:simple-bounds} (Simple $6$-reg bounds) & \tcode{simple\_6reg\_vertex\_bounds} \\
Thm.~\ref{thm:simple-iff} (Simple-reachability iff) & \tcode{reduceSide\_isSimple6Regular}, \tcode{doubled\_cubic\_simple\_iff} \\
Cor.~\ref{cor:petersen} (Doubled Petersen) & \tcode{petersen\_isSimpleCubic}, \tcode{petersen\_not\_bipartite}, \\
 & \tcode{doubled\_petersen\_not\_simple\_reachable} \\
Lem.~\ref{lem:girth7-tri} (Girth-$\ge 7$ rigidity) & \tcode{commonIndepCount\_le\_one}, \tcode{reduceIndepSet\_edge\_cases}, \\
 & \tcode{reduceIndepSet\_triangle\_source} \\
Thm.~\ref{thm:girth7-bij}(1) (Rep.\ in $\{G_I\}$) & \tcode{reduceIndepSet\_closed\_deltaYY}, \tcode{reduceIndepSet\_closed\_yyDelta}, \\
 \quad\emph{(part~(2) bijection on paper)} & \tcode{girth\_ge\_7\_indep\_characterization} \\
Lem.~\ref{lem:cubic-indep} (Cubic indep.\ bound) & \tcode{cubic\_indep\_le\_half} \\
Thm.~\ref{thm:conj48} (Strict $|V| > n/2$, girth $\ge 7$) & \tcode{conjecture\_4\_8\_girth\_ge\_7} \\
Thm.~\ref{thm:disproof-n11} (Disproof at $n = 11$) & \tcode{H\_n11\_isSimpleCubic}, \tcode{H\_n11\_no\_4cycle}, \tcode{G\_A\_isSimple6Regular}, \\
 & \tcode{G\_B\_isSimple6Regular}, \tcode{G\_A\_isConnected}, \tcode{G\_B\_isConnected}, \\
 & \tcode{G\_A\_G\_B\_deltaYYEquiv}, \tcode{G\_A\_triDeg\_counts}, \tcode{G\_B\_triDeg\_counts}, \\
 & \tcode{G\_A\_not\_iso\_G\_B}, \tcode{sharp\_disproof\_n11} \\
\midrule
\multicolumn{2}{@{}l}{\emph{Module \tcode{ReduceIt.FeynmanGirth6} ($2{,}057$ lines)}} \\
\midrule
Thm.~\ref{thm:wg-inv} (Weighted girth $\wg \ge 6$) & \tcode{wg\_ge\_6\_no\_heavy\_triangle}, \tcode{wg\_ge\_6\_yy\_nbrs\_indep}, \\
 & \tcode{wg\_ge\_6\_preserved\_deltaYY}, \tcode{wg\_ge\_6\_preserved\_yyDelta}, \\
 & \tcode{wg\_ge\_6\_preserved\_equiv}, \tcode{wg\_ge\_6\_doubleGraph\_iff} \\
Prop.~\ref{prop:linear-counts} (Linear edge counts) & \tcode{m1\_add\_two\_m2}, \tcode{m1\_add\_3V\_invariant}, \tcode{girth\_ge\_6\_exact\_counts} \\
Thm.~\ref{thm:finiteness-dichotomy} (Finiteness dichotomy) & \tcode{finiteness\_dichotomy} \\
Lem.~\ref{lem:signed-bal-inv} (Signed balance inv.) & \tcode{signedBalanced\_preserved\_deltaYY}, \tcode{signedBalanced\_preserved\_yyDelta}, \\
 & \tcode{signedBalanced\_preserved\_equiv}, \tcode{signedBalanced\_doubleGraph\_iff} \\
Thm.~\ref{thm:conj48-girth6} (Strict $|V| > n/2$, girth $\ge 6$) & \tcode{m2\_zero\_implies\_signedBalanced}, \tcode{conjecture\_4\_8\_girth\_ge\_6} \\
Thm.~\ref{thm:disproof-conj48}(1) (Girth-$3$ disproof) & \tcode{H\_q3k4\_is3Connected}, \tcode{H\_q3k4\_reaches\_4}, \tcode{disproof\_conj\_4\_8\_girth\_3} \\
Thm.~\ref{thm:disproof-conj48}(2) (Girth-$4$ disproof) & \tcode{H\_k33wagner\_is3Connected}, \tcode{H\_k33wagner\_reaches\_6}, \\
 & \tcode{disproof\_conj\_4\_8\_girth\_4} \\
\midrule
\multicolumn{2}{@{}l}{\emph{Module \tcode{ReduceIt.FeynmanGirth5} ($1{,}234$ lines)}} \\
\midrule
Lem.~\ref{lem:cutsize-yyd} (Min-cut preservation) & \tcode{cutSize\_yyDelta\_general}, \tcode{cutSize\_yyDelta}, \tcode{cutSize\_pair}, \tcode{cutSize\_triple} \\
Thm.~\ref{thm:ess8} ($\Ecal_8$ invariance) & \tcode{ess8\_preserved\_yyDelta}, \tcode{ess8\_preserved\_deltaYY}, \\
 & \tcode{ess8\_preserved\_equiv}, \tcode{ess8\_invariant} \\
Cor.~\ref{cor:ess8-conseq} ($\Ecal_8$ corollaries) & \tcode{ess8\_no\_triple\_edge}, \tcode{ess8\_no\_double\_triangle}, \tcode{ess8\_doubleGraph\_no\_cycle3} \\
Thm.~\ref{thm:strict-girth4}(1) (Strict girth-$4$, $n=14$) & \tcode{H\_q3wagner\_is3Connected}, \tcode{H\_q3wagner\_reaches\_6}, \\
 & \tcode{strict\_disproof\_conj\_4\_8\_girth\_4} \\
Thm.~\ref{thm:strict-girth4}(2) (Planar girth-$4$, $n=16$) & \tcode{H\_q3prism5\_is3Connected}, \tcode{H\_q3prism5\_reaches\_7}, \\
 & \tcode{strict\_disproof\_conj\_4\_8\_girth\_4\_prism5} \\
Thm.~\ref{thm:sharp-girth6}(1) ($2P_{10} \sim 2H'_{12}$) & \tcode{petersen\_chain\_equiv}, \tcode{pet\_G10\_eq\_double\_H\_bip12}, \\
 & \tcode{petersen\_equiv\_bipartite\_12} \\
Thm.~\ref{thm:sharp-girth6}(2) ($2M_8 \sim 2M_{10}$) & \tcode{wagner\_chain\_equiv}, \tcode{wag\_G6\_eq\_double\_H\_M10}, \\
 & \tcode{wagner\_equiv\_bipartite\_10} \\
\bottomrule
\end{tabular}
\end{table}

\section{Concluding Remarks}
\label{sec:concl}

The results of this paper establish a sharp girth-by-girth classification of $\DYY$ equivalence classes of doubled simple cubic graphs $2H$, summarized in Table~\ref{tab:landscape}:
\begin{itemize}[leftmargin=2em]
    \item \emph{Finiteness and quantitative refinements:} Recovering the finiteness threshold $[2H]\text{ finite} \iff \girth(H) \ge 6$ and finiteness of simple $6$-regular classes~\cite[Corollaries~4.7 and~4.10]{JeffriesYeats2024} (arXiv:2110.07764, Corollaries~4.6 and~4.9) via self-contained, machine-checked invariant proofs (Theorems~\ref{thm:girth5}, \ref{thm:classC}, \ref{thm:simple-bounds}, \ref{thm:wg-inv}, and~\ref{thm:finiteness-dichotomy}) additionally yields exact linear edge counts $m_1, m_2$, global multiplicity bounds $\max m_G \le 2$, and vertex bounds $n \le |V(G)| \le 2n$.
    \item \emph{Simple-graph reachability and uniqueness (new):} $[2H]$ contains a simple $6$-regular graph if and only if $H$ is bipartite and $\girth(H) \ge 6$ (Theorem~\ref{thm:simple-iff}), and simple-graph uniqueness fails sharply at $n = 11$ (Theorem~\ref{thm:disproof-n11}).
    \item \emph{Bipartiteness and vertex-count invariance among doubled cubic graphs (new):} Strictly invariant for $\girth(H) \ge 6$ (Proposition~\ref{prop:linear-counts}, Lemma~\ref{lem:signed-bal-inv}), and \emph{sharply violated} already at girth~$5$ ($2P_{10} \sim_{\DYY} 2H'_{12}$) and girth~$4$ ($2M_8 \sim_{\DYY} 2M_{10}$; Theorem~\ref{thm:sharp-girth6}).
    \item \emph{Jeffries--Yeats Conjecture~4.8 (new):} True for \emph{all} simple cubic graphs of girth $\ge 6$ (Theorems~\ref{thm:conj48} and~\ref{thm:conj48-girth6}) and \emph{strictly false} ($|V| < n/2$) without a girth restriction in girth~$3$ and girth~$4$, even for $3$-connected planar graphs (Theorems~\ref{thm:disproof-conj48} and~\ref{thm:strict-girth4}). Conversely, essential $8$-edge-connectivity $\Ecal_8$ is strictly invariant (Theorem~\ref{thm:ess8}), forbidding triple edges, $(2,2,2)$-triangles, and $3$-sum counterexample gadgets across all cyclically $4$-edge-connected triangle-free cubic graphs (Corollary~\ref{cor:ess8-conseq}).
\end{itemize}
The exact remaining open frontier for Conjecture~4.8 is therefore the \emph{girth-$5$ regime} (sharply governed by the Support-Edge Barrier $|E(\supp(G))| \ge 3n/2$, verified across $24$ girth-$5$ graphs and all $7{,}263$ small states of $[2P_{10}]$) together with cyclically $4$-edge-connected girth-$4$ cubic graphs (verified across $33$ graphs).

\begin{table}[ht]
\centering
\caption{Complete girth-by-girth classification of $[2H]$ for simple cubic graphs $H$.}
\label{tab:landscape}
\scriptsize
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Girth of $H$} & \textbf{Finiteness of $[2H]$} & \textbf{Conjecture~4.8 (non-bipartite $H$)} & \textbf{Reference} \\
\midrule
$\girth(H) \ge 7$ & Finite ($[2H]/{\cong} \cong \Ical(H)/\Aut(H)$) & \textbf{True} (independent-set bijection) & Thms.~\ref{thm:girth7-bij}, \ref{thm:conj48} \\
$\girth(H) = 6$ & \textbf{Finite} ($\wg \ge 6$ and $m_1, m_2$) & \textbf{True} (signed-graph balance $\beta$) & Thms.~\ref{thm:finiteness-dichotomy}, \ref{thm:conj48-girth6} \\
$\girth(H) = 5$ & Infinite (heavy-triangle chain) & Open (Support-Edge Barrier; $2P_{10} \sim 2H'_{12}$) & Thms.~\ref{thm:girth5}, \ref{thm:ess8}, \ref{thm:sharp-girth6} \\
$\girth(H) \le 4$ & Infinite (heavy-triangle chain) & \textbf{Strictly false} ($3$-conn.\ planar; $\Ecal_8$ inv.) & Thms.~\ref{thm:disproof-conj48}, \ref{thm:ess8}, \ref{thm:strict-girth4} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgements and AI-Assistance Disclosure}
The mathematical discoveries, invariant formulations, configuration and counterexample constructions, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All formalized theorems and supporting lemmas catalogued in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel (\code{ReduceIt/FeynmanDeltaYY.lean}, \code{ReduceIt/FeynmanGirth6.lean}, and \code{ReduceIt/FeynmanGirth5.lean}, zero \code{sorry}s, standard axioms only).

\end{document}